\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=156mm,textheight=236mm,headheight=14pt,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,tikz}
\definecolor{ink}{HTML}{164766}
\definecolor{split}{HTML}{983D21}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={The Zarankiewicz problem and regular completion at side q²+q+2},pdfauthor={Yeongjun Kim},
pdfkeywords={Zarankiewicz problem, C4-free bipartite graphs, rectangle-free arrays, regular completion, finite projective planes, degree spreads}}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Good}{\operatorname{Good}}
\newcommand{\ind}[1]{\mathbf{1}_{\{#1\}}}
\newcommand{\miss}{\mathcal{P}}
\newcommand{\fullmiss}{\ell}
\newcommand{\vac}{\mathcal Z}
\newcommand{\dd}{\Delta}
\newcommand{\core}{\mathcal C}
\allowdisplaybreaks[1]
\begin{document}
\begin{center}
{\LARGE\bfseries The Zarankiewicz problem\\[4pt]
and regular completion at side $\boldsymbol{q^2+q+2}$\par}
\medskip
{\large Yeongjun Kim\par}
\smallskip
{\small Department of Mathematics Education, Seoul National University\par
\href{https://orcid.org/0000-0001-8809-2154}{ORCID 0000-0001-8809-2154}\par}
\end{center}
\begin{abstract}
The Zarankiewicz number $z(n)$ is the largest number of ones in an
$n\times n$ binary matrix in which no two rows have ones in the same two columns.
Whenever a projective plane of order $q$ exists, its incidence
matrix attains the maximum at side $q^2+q+1$.
We study the next side, $n=q^2+q+2$. For every prime power $q\ge7$,
except possibly when $q$ itself is a prime of the form $4s^2+1$, we prove
$z(n)=(q+1)(q^2+q+1)+3$. In this range every maximizer comes from a
projective plane by one of two splitting constructions. We determine
all ordered pairs of row and column degree spreads, where the spread
is the difference between the largest and smallest degrees. The
minimum on each side is $\lceil(q-2)/2\rceil$, attained simultaneously.

The proof gives a completion criterion for every integer $q\ge7$.
Put $k=q+1$ and $P=k(n-1)$. For a rectangle-free array with
$e\ge P+3$ ones, let $R$ and $S$ count the rows and columns of degree
below $k$. A rectangle-free $k$-regular completion exists exactly when
all degrees are at most $k$ and $kn-e\le RS$. It is unique and fills
precisely the individually addable cells. Every array with at least
$P+4$ ones completes. At $P+3$ ones each failure of completion yields
a projective plane of order $q$. We also prove Yan's Conjecture~9.3
on insertion under degree bounds for $q\ge7$.
\end{abstract}
\noindent{\small\textit{Keywords.} Zarankiewicz problem, $C_4$-free bipartite graphs, rectangle-free arrays,
regular completion, finite projective planes, degree spreads.\par
\par}
\section{The completion problem}\label{sec:intro}

How many ones can we put in a square binary matrix if no four of them
form the corners of a rectangle? In this case of the Zarankiewicz
problem, a projective plane of order $q$ gives an exact answer at
side $q^2+q+1$. Its incidence matrix has $q+1$ ones per row and covers
each pair of columns exactly once. Even if we rearranged all the marks, one more would force
a repeated pair. Indeed, for a fixed total the rows cover the fewest
pairs, counted with multiplicity, when their sizes differ by at most one.

What changes when we add one row \emph{and} one column? At order
seven the side grows from $57$ to $58$, but the maximum grows by
just three, from $456$ to $459$ \cite[Theorem 1.2]{Yan}. We will see
why the number three recurs at higher orders and how to recognize
the arrays that attain the bound.

\begin{definition}\label{def:objects}
Unless a different range is specified, fix an integer $q\ge7$ and put
\[
 k=q+1,\qquad N=q^2+q+1,\qquad n=N+1=k(k-1)+2,\qquad P=kN .
\]
An array is a set of marked cells in a binary matrix. It is
\emph{rectangle-free} if distinct rows have at most one marked column
in common. Equivalently, its bipartite incidence graph is $C_4$-free.
Write $z(m,b)$ for the maximum size of such a set on an $m\times b$
board and $z(b)=z(b,b)$.
Unless specified otherwise, $A$ is rectangle-free of side $n$ and
has $e$ marks. A \emph{completion} is a rectangle-free superset of
$A$ on the same labelled board with every row and column of degree $k$.
Write $R$ and $S$ for the numbers of rows and columns, respectively,
of degree less than $k$. Let $\vac(A)$ be the set of blank cells whose
individual insertion preserves rectangle-freeness.
\end{definition}

A projective plane of order $q$ has $N$ points and $N$ lines, all of
degree $k$, with exactly one join per point pair and one intersection
per line pair. A $k$-regular rectangle-free array of side $N$ already
has these properties, since $k(k-1)=N-1$. In either direction of this
count the sets reached in two steps are disjoint apart from the starting
object. At side $n$ the same count leaves exactly one other point
unjoined to each point, and exactly one line disjoint from each line.
The resulting geometry is called a \emph{regular antipodal plane}
\cite[pp.~1--2]{ABW}.

\paragraph{Two ways to place 459 marks.}
Take a projective plane of order seven. Choose a line $L$ and a point
$p$ off $L$. Add a row $I$ and a column $x$, and mark $(L,x)$, $(I,p)$
and $(I,x)$. The new row meets $L$ only at $x$. This is Yan's construction
\cite[Construction 3.1]{Yan}. Row $L$ already has nine marks, so adding
marks cannot make all degrees eight.

Can completion still fail if every degree is at most eight?
In the same plane, replace two intersecting lines by three and
split a point as in Figure~\ref{fig:split}. Divide the seven points
of $L_*$ other than $r$ into sets of sizes $|A_0|=4$ and $|C_0|=a=3$.
Here are the degrees in both examples, with superscripts denoting
multiplicity.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Construction & Row degrees & Column degrees & Marks\\
\midrule
Three new marks & $9,8^{56},2$ & $9,8^{56},2$ & $459$\\
Split with $a=3$ & $8^{56},6,5$ & $8^{56},6,5$ & $459$\\
\bottomrule
\end{tabular}
\end{center}
The second array needs five more marks. Only two rows and two
columns have room, leaving at most four cells. These two elementary
obstructions turn out to be exhaustive.

\begin{theorem}[Completion criterion]\label{thm:criterion}
Suppose $e\ge P+3$. A completion exists if and only if
\[
 \text{every row and column has degree at most }k
 \qquad\text{and}\qquad kn\le e+RS .
\]
If it exists, it is unique and equals $A\cup\vac(A)$.
\end{theorem}

Every new mark must lie in the $R$ by $S$ subarray on deficient
rows and columns. This proves necessity. The product $RS$ counts
even the occupied cells of this subarray. It also ignores rectangles
that several insertions might create together. The content of
sufficiency is that neither issue calls for an extra test in this
range. The criterion applies to each labelled input, whether or not
it is extremal.

\begin{theorem}[Boundary]\label{thm:boundary}
Every noncompletable array with $P+3$ marks gives a projective plane
of order $q$. Conversely, every such plane gives a noncompletable
array with $P+3$ marks.
\end{theorem}

There are two ways to recover the plane. An excessive degree forces
a square of side $q^2-1$ whose rows can be regrouped to reconstruct
the missing incidences. Under the degree bound, failure concentrates
the deficit on one or two objects on each side. We identify two
points and replace three lines by two. These two operations, reversed,
and deletion from a regular array give the three structural types in
Theorem~\ref{thm:classes}.

\begin{mainthm}\label{thm:A}
Every rectangle-free array of side $n$ with at least $P+4$ marks
has a unique completion.
\end{mainthm}

How large a deficit still guarantees completion? Theorem~\ref{thm:A}
covers deficits through $q-3$. By Theorem~\ref{thm:boundary}, the next
deficit $q-2$ admits a counterexample exactly when a projective plane of order $q$ exists.

\begin{definition}\label{def:threshold}
For $h\in\mathbb Z_{\ge0}$, let $\Good(q,h)$ mean that every
rectangle-free array of side $n$ with $e+h\ge kn$ has a completion.
When it exists, write $D(q)=\max\{h:\Good(q,h)\}$.
\end{definition}

\begin{mainthm}\label{thm:B}
The integer $D(q)$ exists and $D(q)\ge q-3$. Moreover,
\[
 D(q)=q-3\quad\Longleftrightarrow\quad
 \text{there exists a projective plane of order }q .
\]
If no such plane exists, $\Good(q,q-2)$ holds.
\end{mainthm}

The distinction between $kn$ and $z(n)$ matters. If there is no
regular array, Theorem~\ref{thm:A} rules out every array with at
least $P+4$ marks. This gives an application to exact extremal numbers.

\begin{cor}\label{cor:powers}
Let $q\ge7$ be a prime power. Unless $q$ itself is a prime of the
form $4s^2+1$ with $s$ an integer, we have
\[
 z(q^2+q+2)=(q+1)(q^2+q+1)+3 .
\]
\end{cor}

This includes all higher powers of primes of the indicated form.
At $q=8$ we use \cite[Theorem 2.8]{ABW}.
Appendix~\ref{app:eight} gives a direct check.

For $q\ge7$, a rectangle-free array of side $n$ with at least $P+4$
marks exists if and only if a regular antipodal plane of order $q$
exists. One direction is Theorem~\ref{thm:A}. Conversely, the
incidence array of such a plane has $kn=P+q+1$ marks.
The only examples of regular antipodal planes known to us have
orders $2$ and $3$. Payne's conjecture \cite[p.~268]{Payne72}
specializes here to nonexistence for all $q\ge4$.
Adriaensen, Bamberg and Williford \cite[Corollary 2.9]{ABW}
exclude orders $4$ through $14$.
Whenever $q\ge7$ and no such plane exists, every rectangle-free array
of side $n$ with at least $P+3$ marks has exactly $P+3$ and belongs
to type~2 or~3 of Theorem~\ref{thm:classes}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  old/.style={line width=.9pt,draw=ink},
  new/.style={line width=.9pt,draw=split},
  group/.style={draw=black!60,rounded corners=1.5pt,fill=white,
        minimum height=5.4mm,minimum width=8mm,inner sep=1.5pt},
  dot/.style={circle,fill=black,inner sep=1.65pt}]
  \draw[old] (-2.50,0)--(2.50,0) node[right] {$L_*$};
  \draw[old] (0,.38)--(0,-2.23) node[below] {$T_*$};
  \node[dot,label=above right:$r$] at (0,0) {};
  \node[group] at (-1.43,0) {$A_0$};
  \node[group] at (1.43,0) {$C_0$};
  \node[group] at (0,-.91) {$Z_0$};
  \node[dot,label=right:$d$] at (0,-1.87) {};
  \draw[->,thick] (2.62,-.97)--(4.16,-.97);
  \begin{scope}[shift={(7.08,0)}]
    \draw[new] (0,0)--(-2.04,-2.06);
    \draw[new] (0,0)--(2.04,-2.06);
    \draw[new] (-2.45,-2.06)--(2.45,-2.06) node[right] {$T$};
    \node[dot,label=above:$r$] at (0,0) {};
    \node[dot,label=below:$p$] at (-2.04,-2.06) {};
    \node[dot,label=below:$p'$] at (2.04,-2.06) {};
    \node[group] at (-1.02,-1.03) {$A_0$};
    \node[group] at (1.02,-1.03) {$C_0$};
    \node[group] at (0,-2.06) {$Z_0$};
    \node at (-.88,-.31) {$i$};
    \node at (.93,-.31) {$M$};
  \end{scope}
\end{tikzpicture}
\caption{The point split (type~3). Boxes denote sets of points.
Replace $L_*,T_*$ by $i,M,T$. Of these, only $i$ and $M$ contain $r$.
Split $d$ into $p,p'$. On each other line through $d$ use $p$
if the line meets $C_0$, and $p'$ if it meets $A_0$.
Here $a=|C_0|$ and $Z_0=T_*\setminus\{r,d\}$.}
\label{fig:split}
\end{figure}

\paragraph{What goes wrong at order five?}
Take $a=2$ in Figure~\ref{fig:split} for the plane $\mathrm{PG}(2,5)$.
On the resulting $32\times32$ board, $e=189=P+3$ and all degrees
are at most six. Although $kn-e=3\le RS=4$, no blank can be filled
(Section~\ref{sec:classes}, p.~\pageref{ex:five}).
For the whole family of point splits the upper bound $4$ on $RS$
falls strictly below the deficit $q-2$ precisely when $q\ge7$.

\subsection{Related results}
Hatala, H\'eger and Mattheus \cite[Lemma 4.5]{HHM21} proved for
$q\ge5$ that $z(n)\le kn$ and that equality forces regularity.
In a paper on three plane orders, Yan \cite[Theorem 1.2]{Yan}
gives the exact values
$z(58)=459$, $z(74)=660$ and $z(92)=913$ for $q=7,8,9$.
We recover these values in Section~\ref{sec:threshold}.

For $q\ge4$, Yan \cite[Theorem 1.1(b) and Lemma 5.2]{Yan}
assumes $z(N,q^2)\le kq^2+1$ and deduces from $z(n)\ge P+4$
the existence of a regular configuration or a system of deficit
$1\le T\le q-3$ admitting no further insertion subject to the degree
bound. Yan rules out the second alternative for the entire interval
$1\le T\le q-3$ at each of the three orders above
\cite[pp.~7--11]{Yan}. We use related counts of missing joins and common
partners \cite[Lemmas 2.1, 2.2, 7.1 and 7.2]{Yan}. An exchange of
one incidence allows us to handle all $q\ge7$ without enumerating
deficit patterns. At $P+3$ the deficit under the degree bound is
$q-2$, outside that reduction.

In a second paper Yan \cite[Definition 1.1]{YanCapped} calls a
rectangle-free array \emph{capped} if all degrees are at most $k$,
and a capped array \emph{cap-terminal} if no insertion preserves
both properties. For $q\ge4$ put $F=\lfloor(q-1)/3\rfloor$.
Yan \cite[Theorems 1.2 and 1.3]{YanCapped} proves completion at
positive deficit $\delta=kn-e$ in the two ranges
\[
 \begin{aligned}
  &1\le\delta\le\min(60,F),\\
  &1\le\delta\le F,\qquad
    q\ge\delta+2+\lfloor3(\delta-2)^2/20\rfloor .
 \end{aligned}
\]
The first proof uses finite computations. The second is a counting
argument and can apply beyond deficit $60$. Yan's Conjecture~9.3
\cite[p.~14]{YanCapped} concerns the interval $F<\delta\le q-3$.
Corollary~\ref{cor:capped} covers all positive deficits through
$q-3$ for $q\ge7$.

With one extra row, Dam\'asdi, H\'eger and Sz\H{o}nyi
\cite[Corollary 3.27]{DHS13} proved $z(N+1,N)\le P+1$ and
characterized equality by splitting a point of a plane. In particular,
deleting a vertex of degree two from a boundary array already gives
their equality case. Our recovery also covers arrays of larger minimum
degree. Davies \cite[Theorems 1 and 2]{Davies} gives the rectangular
bounds we use for excessive degrees. At $m=q^2$ the first gives
$z(N,q^2)\le kq^2+1$ by transposition. This settles the rectangular
bound in Yan's Conjecture~9.1 \cite{YanCapped}.
Davies also studies completion
to a plane with $N$ columns \cite[Theorem 3]{Davies} and recovery
from smaller squares \cite[Theorems 1 and 5]{DaviesNear}. Here
completion preserves all $N+1$ labels on each side.

For ordinary graphs, He, Ma and Yang \cite[Theorem 1.3 and Section 4]{HMY}
prove unique containment in a polarity graph at high density for
large even $q$ on $N$ vertices. A related idea in our bipartite setting
is to count edge-disjoint paths of length three when recovering an
incidence. The arithmetic restrictions on a regular target go back
to Payne \cite[p.~277]{Payne72}.
The one missing join per point also distinguishes this geometry from
the almost projective planes in \cite[Section 1]{BJS}, where the
exceptional pairs have two joins.

\subsection{Two ideas behind the criterion}
View rows as lines and columns as points. For the sufficiency proof
assume all degrees are at most $k$ and put $\delta=kn-e\le k-3$.
Transpose if necessary so that $R\ge S$. Each deficient row must
have at least as many blank cells in the deficient columns as it has
marks left to receive. We call this the row condition~\eqref{eq:D}.
Section~\ref{sec:exceptions} shows that a violation forces the split
in Figure~\ref{fig:split} and hence $\delta>RS$.

\paragraph{Reading erasures from a row.}
Imagine that the array was obtained by erasing marks from a regular
one. Let line $i$ have lost $t$ points. A full point $x$ still on $i$
and on no other damaged line now misses precisely those $t$ points
and the one point that it missed before. Two such points have different original partners,
since each partner also misses just one point. Intersecting their missed sets recovers the
erasures. When $R+S<k$, Section~\ref{sec:small} makes this reasoning
work without assuming a regular parent. The main difficulty is to
show that the entries recovered in different rows fit together.

\newpage
\paragraph{Moving one mark.}
When $R+S\ge k$, use induction on $\delta+R+S$. If a mark can be
added, we do so. Otherwise every blank $(i,p)$ is blocked by a
three-edge path $i,z,y,p$ of incidences. Sections~\ref{sec:large-local}
and~\ref{sec:large-pairs} find a blank with just one such path where,
after a possible transposition, $i$ needs one mark and $y$ is also
deficient. Move $(y,p)$ to $(i,p)$. This breaks the only obstruction
and fills row $i$. In the two rows and columns of the path, with
a dot for a blank, this gives
\[
 \begin{array}{c|cc}
     &z&p\\ \hline
    i&1&\cdot\\
    y&1&1
 \end{array}
 \quad\xrightarrow{\ \text{move in column }p\ }\quad
 \begin{array}{c|cc}
     &z&p\\ \hline
    i&1&1\\
    y&1&\cdot
 \end{array}\,.
\]
Row $y$ was already deficient. Thus the deficit stays fixed and
$R+S$ drops by one. The new sum is at least $k-1$, above the
maximum of four in the split obstruction.

Induction would now complete the modified array. But the vacated
cell has just one path, running back through $z$. It must remain blank,
and adding $\delta$ marks can give it at most $\delta$ more paths,
since the paths for one blank are edge-disjoint. A blank in a regular array
requires at least $k-1>1+\delta$ such paths. This contradiction is the reason
for looking for a single movable mark.

\paragraph{Why must there be a move?}
In the saturated case, recall that $R\ge S$, $R+S\ge k$ and the
row condition holds. Each deficient row that needs more than one
mark uses at least two units of deficit. Hence at least
$2R-\delta\ge k-\delta\ge3$ rows need exactly one mark.
Suppose no such exchange is possible in either orientation.
On each of these rows we find a full point lying on no other deficient
row. It misses just two points. We show that all such full points
on a given row miss the same pair, and that both members of the pair
are deficient. Comparing the pairs across rows forces equality in
several counting bounds. The last step rules out the resulting
configurations.

\paragraph{A first reading.}
After Section~\ref{sec:local}, one can read the statements of
Propositions~\ref{prop:small} and~\ref{prop:large} and continue with
Section~\ref{sec:exceptions}. Those two propositions are the only
results of Sections~\ref{sec:small}--\ref{sec:large-pairs} needed later.
Section~\ref{sec:induction} gives the induction and proves the criterion
and capped insertion without external extremal bounds.

The first external extremal bounds enter in Section~\ref{sec:long},
where we use Davies's results to deal with excessive degrees.
Section~\ref{sec:threshold} proves the threshold and extremal results.
For the constructions and the possible degree spreads one can go
directly to Section~\ref{sec:classes}.

\paragraph{Formal verification.}
The ancillary Lean project covers the criterion, insertion,
completion, plane recovery, the existence and equality criterion for
$D(q)$, and the classifications of arrays and degree spreads.
It proves Corollary~\ref{cor:powers} throughout its stated range.
At order eight, Lean checks the search in Appendix~\ref{app:eight}
without assuming the classification of biplanes.
Propositions~\ref{prop:small} and~\ref{prop:large} appear as
\href{https://github.com/yeongjun-math/zarankiewicz-grid/blob/5968c82e3f42aa51f4b2973261b4829a3718b91d/lean/Grid/Small/Results.lean#L85}{\texttt{Grid.Small}}
and
\href{https://github.com/yeongjun-math/zarankiewicz-grid/blob/5968c82e3f42aa51f4b2973261b4829a3718b91d/lean/Grid/Large/Results.lean#L22}{\texttt{Grid.Large}}.
See p.~\pageref{tab:lean} for the correspondence.

\section{Paths and missing joins}\label{sec:local}

We call rows \emph{lines} and columns \emph{points}, writing $p\in i$
for a mark. We also write $i\cap j$ for the unique intersection
point when two distinct lines meet. Two distinct lines \emph{avoid} each other if disjoint. A point $x$
\emph{misses} the set $\miss_x$ of points other than $x$ that are not
collinear with it. For $p\notin i$ a \emph{connector} is a line $y$
through $p$ meeting $i$. Its intersection $z$ with $i$ gives a path
$i,z,y,p$ in the incidence graph. Write $\kappa(i,p)$ for the number
of these paths. The array is \emph{saturated} if no blank is individually
addable.

\begin{lemma}\label{lem:paths}
A blank is addable precisely when $\kappa=0$. For a fixed blank the
paths have disjoint edge sets. In a regular array every blank has
at least $k-1$ paths.
\end{lemma}
\begin{proof}
A rectangle created by the insertion is equivalent to such a path.
Distinct connectors use distinct intersections on $i$ by uniqueness of
a join through $p$. Their other edges lie in distinct rows different
from $i$. In a regular array the $k$ lines through $p$ cover $k(k-1)$
other points, leaving exactly one missed point. Thus at least $k-1$
points of $i$ give paths.
\end{proof}

\begin{definition}\label{def:local}
In Sections~\ref{sec:local}--\ref{sec:induction}, until we return to
Theorem~\ref{thm:criterion}, assume that all degrees are at most $k$.
Set
\[
 u_i=k-|i|,\qquad v_p=k-\deg p,\qquad
 \delta=kn-e=\sum_i u_i=\sum_p v_p,\qquad \dd=k-3.
\]
Thus $\dd=q-2$ is the deficit at $e=P+3$.
An object of positive deficit is \emph{deficient}, one of deficit zero
is \emph{full}, and a line of deficit one is a \emph{unit line}.
Let $X,Y$ be the deficient lines and points, so $|X|=R$, $|Y|=S$.
We refer to $R+S$ as the size of the support of the deficits.
\end{definition}

\paragraph{Which points record a missing entry?}
A full point of $i$ lying on no other deficient line is
\emph{ordinary on $i$}. Write $O_i$ for these points and $H_i=|O_i|$.
A point we could add to $i$ must be missed by every point already
on $i$. We first test only the ordinary points. When $H_i>0$, put
\[
 C_i=\bigcap_{x\in O_i}\miss_x .
\]
This definition applies to full lines as well.

\paragraph{Two erasures on a board of side fourteen.}
For this illustration only take $q=3$, outside the range of
Theorem~\ref{thm:criterion}. Label rows and columns modulo $14$ and
give row $j$ the points $j+\{0,1,4,6\}$. The six positive differences
of the four representatives are $1,\ldots,6$, so all twelve directed
differences are distinct modulo $14$. The array is rectangle-free
and every degree is four. Erase $0$ and $1$ from row $0$.
Its remaining points $4,6$ are ordinary. They previously missed
$11,13$, respectively, since the unused nonzero difference is $7$.
Now
\[
 \miss_4=\{0,1,11\},\qquad \miss_6=\{0,1,13\},\qquad C_0=\{0,1\}.
\]
The intersection recovers both erasures. In general we must prove
that $C_i$ has the right size and that the proposed insertions are
compatible across rows.

\paragraph{Local notation.}
A full line containing only full points is \emph{clean}.
The first two rows of the table give dual counts. A count of
deficient objects and the sum of their deficits may differ.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Objects counted & Number & Total deficit\\
\midrule
Deficient points on $i$ & $J_i=|i\cap Y|$ & $E_i=\sum_{p\in i}v_p$\\[3pt]
Deficient lines through $x$ & $a_x=|\{j\in X:x\in j\}|$ & $F_x=\sum_{j\ni x}u_j$\\
\midrule
Other deficient lines avoiding $i$ & $w_i$ & $W_i$ (Section~\ref{sec:large-local})\\
Other full lines avoiding $i$ & $M_i$ & $0$\\
Full points missed by $x$ & $\fullmiss(x)=|\miss_x\setminus Y|$ & $0$\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Two tests.}
Only $S-J_i$ deficient points are absent from row $i$. To fill the
row we need at least $u_i$ of them, giving the necessary condition
\begin{equation*}\tag{D}\label{eq:D}
 u_i+J_i\le S\qquad (i\in X).
\end{equation*}
A second test asks whether the exchange in the introduction is
unavailable. For every blank with a unique path $i,z,y,p$, require
\begin{equation*}\tag{U}\label{eq:U}
 (u_i=1\ \Longrightarrow\ u_y=0)
 \quad\text{and}\quad (v_p=1\ \Longrightarrow\ v_z=0).
\end{equation*}
If the first implication fails, moving $(y,p)$ to $(i,p)$ fills
$i$ and leaves $y$ deficient. Failure of the second gives the same
move after transposition. Thus \eqref{eq:U} is symmetric. We impose
\eqref{eq:D} only in the chosen orientation.

\begin{lemma}[Forced entries]\label{lem:forced}
Suppose $\delta\le k-2$ and $B$ is a completion of $A$. Then
$B=A\cup\vac(A)$, so the completion is unique.
\end{lemma}
\begin{proof}
An existing path forbids insertion. If an initially addable blank
remained blank in the completion, each of its at least $k-1$ final
paths would use an added mark. By Lemma~\ref{lem:paths} these marks
are distinct, whereas only $\delta$ marks were added.
\end{proof}

\paragraph{The gap in the path count.}\label{par:gap}
Suppose again that a completion exists. An original blank filled in
the completion has no path in $A$. A blank left unfilled has at
least $k-1$ paths in the completion. At most $\delta$ of these use
added marks, since the paths are edge-disjoint. Thus every original
blank satisfies
\[
 \kappa(i,p)=0 \qquad\text{or}\qquad \kappa(i,p)\ge k-1-\delta .
\]
For $\delta\le k-3$, \emph{one blank with exactly one path rules out
completion}. We will apply this observation to the array obtained
after the exchange.

\paragraph{Counting from a line or a point.}
The basic count starts with all $n-1$ other objects on one side
and subtracts those reached in two steps. Rectangle-freeness makes
the subtraction exact. For example, shortening a line by one removes
$k-1$ potential intersections, while a deficit at a point still on it
removes one intersection per unit of deficit.

\begin{lemma}[Local counts]\label{lem:counts}
For $t=u_i$ we have
\begin{align}
 M_i&=1+(k-1)t+E_i-w_i, &
 |\miss_x|&=1+(k-1)v_x+F_x .\label{eq:counts}\\
 H_i&\ge k-t-J_i-R+\ind{i\in X}+w_i, &
 |\miss_x|&=t+1\quad(x\in O_i).\label{eq:ordinary}
\end{align}
For a full point $x$ outside a line $M$, the number of lines through
$x$ avoiding $M$ is
\begin{equation}\label{eq:avoid}
 u_M+|\miss_x\cap M|.
\end{equation}
Every full line avoiding $i$ meets $\miss_x$ for every full $x\in i$.
Each clean line has a unique disjoint line, called its \emph{mate}.
If the clean line contains $x$, its mate contains all full points of
$\miss_x$.

For $x\in O_i$, at least
\begin{equation}\label{eq:clean}
 k-1-S+J_i+|\miss_x\cap Y|
\end{equation}
of the lines through $x$ other than $i$ are clean. Among those $k-1$
lines the number avoiding a line $M$ with $x\notin M$ is
\begin{equation}\label{eq:lambda}
 \lambda_x(M)=u_M-1+|M\cap(i\cup\miss_x)|.
\end{equation}
\end{lemma}
\begin{proof}
Subtract $\sum_{p\in i}(k-1-v_p)$ from $n-1$ and then subtract
$w_i$ to count full avoiders. The dual count gives $|\miss_x|$.
Each other deficient line meeting $i$ removes at most one candidate
from its $k-t-J_i$ full points, and $F_x=t$ on $O_i$.
Exactly $|M|-|\miss_x\cap M|$ lines through a full $x\notin M$
meet $M$, giving \eqref{eq:avoid}. If a full line avoids $i$, the
$k-1$ lines through $x\in i$ other than $i$ cannot cover it.
A clean line avoids just one line by \eqref{eq:counts}. The mate
itself need not be full. A full
point missing $x$ must have a line avoiding the clean line through
$x$, by \eqref{eq:avoid}, proving the mate assertion.

For ordinary $x$, all other lines through $x$ are full and, with $x$
removed, partition the points outside $i\cup\miss_x$. Each unclean
one uses a different deficient point there. Each point of $M$ there
accounts for one line meeting $M$. These give the last two counts.
\end{proof}

We shall often use the following consequence. If $K$ clean lines
through $x$ have a common mate $M$ and a full $w\in M$ is collinear
with $x$, then
\begin{equation}\label{eq:matecost}
 K\le\fullmiss(w)=|\miss_w\setminus Y|\le 1+F_w .
\end{equation}
Indeed, $w$ misses a point on each of the $K$ lines. The missed points
are full, different from $x$, and hence distinct.
Also, if $\delta\le\dd$ and $p\notin i$ is full, then
\begin{equation}\label{eq:fullblank}
 \kappa(i,p)=|i|-|\miss_p\cap i|\ge k-u_i-(1+\delta-u_i)
 = k-1-\delta\ge2 .
\end{equation}
The same holds for full $i$ by transposition.

\begin{lemma}[Intersection of missed sets]\label{lem:intersect}
Assume $1\le\delta\le\dd$. Let $i$ have $1\le t=u_i\le k-4$ and
$H_i\ge1$. Except possibly when $t=1$, $w_i=k-4$ and $E_i=0$,
\[
 t\le |C_i|\le t+1,\qquad C_i=\bigcap_{x\in O_i}\miss_x .
\]
\end{lemma}
\begin{proof}
Every full line avoiding $i$ must meet every one of the missed sets.
We count how many such lines can meet their intersection, then bound
the remaining lines using pairs of points.

Fix $x\in O_i$ and put $c=|C_i|$. Since $|\miss_x|=t+1$, the upper
bound follows. Each point off $i$ lies on at most $k-1$ full avoiders
of $i$, by its degree if deficient and by \eqref{eq:fullblank} if
full. At most $c(k-1)$ full avoiders therefore meet $C_i$.

Every remaining full avoider contains a point $p\in\miss_x\setminus C_i$.
For each such $p$, choose $y\in O_i$ with $p\notin\miss_y$.
The remaining avoiders through $p$ must also meet
$\miss_y\setminus C_i$. Their intersections there are disjoint,
since those lines already share $p$. Thus at most $t+1-c$ of them
pass through $p$. Allowing $y$ to depend on $p$ lets us bound the
intersection of the whole family. The two-set bound in
\cite[Lemma 7.2]{Yan} counts pairs from two set differences.

If $c<t$, write $s=t-c$. We obtain
\begin{align}
 M_i&\le c(k-1)+(s+1)^2,\nonumber\\
 M_i-c(k-1)-(s+1)^2&=s(k-3-s)+E_i-w_i.\label{eq:paircost}
\end{align}
For $1\le s\le t\le k-4$ we have
$s(k-3-s)-(k-4)=(s-1)(k-4-s)\ge0$. Also
$w_i\le\delta-t\le k-3-t$. Thus $w_i<k-4+E_i$ except in the
stated case, making the difference in \eqref{eq:paircost} positive,
a contradiction.
\end{proof}

\section{Simultaneous insertion when the support is small}\label{sec:small}

In this section assume
\[
 1\le\delta\le\dd,\qquad R\ge S,\qquad R+S<k,\qquad \eqref{eq:D}.
\]
The positive margin $k-R-S$ ensures that there are ordinary points
to test on every line. To keep track of this margin and of the slack
in \eqref{eq:D}, put
$\tau=k-R-S\ge1$, $d_0=k-S=R+\tau\ge(k+1)/2$ and
$\epsilon_i=S-u_i-J_i\ge0$ (also for full lines). Then
\begin{equation}\label{eq:smallH}
 H_i\ge \tau+\epsilon_i+\ind{i\in X}+w_i .
\end{equation}
For distinct deficient lines $i,M$ of deficits $t,h$ we have
\begin{equation}\label{eq:two}
 t+h\le\delta-(R-2)\le S+\tau-1\le d_0-1 .
\end{equation}
We will fill each deficient line $i$ with $C_i$. Two issues arise.
An ordinary point may miss a full point, which cannot be inserted.
Lemmas~\ref{lem:few} and~\ref{lem:tags} show that at most one such
point is missed per ordinary point and that it cannot persist in
the intersection. Lemma~\ref{lem:exact} fixes the size of $C_i$.
The second issue is that distinct enlarged lines might meet twice.
We settle this in Proposition~\ref{prop:small}.

\begin{lemma}\label{lem:few}
For every line $i$ and every $x\in O_i$, $\fullmiss(x)\le1$.
Moreover, $H_i\ge2$ for every line.
\end{lemma}

\begin{proof}
Two missed full points would force all the clean lines from $x$ to
have the same mate $M$. We first locate $M$, then use the ordinary
points on $M$ to count how much deficit would be needed off both lines.

Suppose $x\in O_i$ misses at least two full points. Then $t=u_i\ge1$
and $H_i\ge2$. By \eqref{eq:clean}, at least
\[
 K_x=d_0-1+J_i+|\miss_x\cap Y|
\]
clean lines through $x$ other than $i$ have a common mate $M$, since
all their mates contain the same two points. In particular $x\notin M$.
Write $h=u_M$.

\smallskip\noindent\emph{The mate is deficient.}
Suppose $M$ is full. At most one full point of $M\setminus i$ is
collinear with $x$. Two such points would, by \eqref{eq:matecost},
require at least $2(d_0-2)\ge k-3$ units of line deficit outside $i$,
since the only line they share is full. This exceeds $\delta-t$.
Consequently $\fullmiss(x)\ge k-S-2=d_0-2\ge3$.
Now $2\le t\le S\le(k-1)/2\le k-4$. Lemma~\ref{lem:intersect}
shows that at least two of these full points are missed by every
$x'\in O_i$. Thus the clean lines from two ordinary points, excluding
$i$, all avoid $M$. They are distinct and number at least
$2(d_0-1)\ge k-1$, whereas $1+E_M\le k-2$.

\smallskip\noindent\emph{A bound on the number of full points missed.}
We claim that $\fullmiss(x)<d_0-1$ for every ordinary point. Otherwise
$t\ge d_0-2$ and \eqref{eq:two} forces
$t=d_0-2$, $h=1$, $R=S$, with all deficient lines other than $i$
of deficit one. Again the common intersection forces the same mate
$M$ for all $x'\in O_i$. An ordinary point $y$ on $M$ misses just
two points. It cannot be collinear with any $x'\in O_i$, by
\eqref{eq:matecost}. Hence $H_i=2$ and $\miss_y=O_i$.
Equation~\eqref{eq:smallH} gives $\tau=1$, $\epsilon_i=w_i=0$, so
\[
 k=2S+1,\qquad t=S-1,\qquad J_i=1,\qquad S\ge4 .
\]
The $S-1$ nonordinary full points of $i$ are met separately by the
other $S-1$ deficient lines. Now $K_x\ge S+1$. A full $w\in M\setminus i$
collinear with $x$ would need $F_w-h\ge S-1$, but
$\delta-t-h\le S-2$. Hence $k-1-J_M-1\le|\miss_x|=S$, giving
$J_M\ge S-1$. All clean lines from $y$ other than $M$ have mate $i$,
as $\miss_y=O_i$. Choose a full point $z$ of $i$ met by a deficient
line other than $i,M$. It is collinear with $y$ and $F_z=t+1$.
Interchanging the roles in \eqref{eq:matecost} gives
\[
 S+1=1+F_z\ge k-1-S+J_M\ge 2S-1,
\]
a contradiction. This proves the claim.

For any $x$ as at the start of the proof, we now have
$O_M\subseteq\miss_x$. Indeed, if $y\in O_M$ were collinear with $x$,
then \eqref{eq:matecost} would give $\fullmiss(y)\ge K_x\ge d_0-1$,
contrary to the claim just proved for $y$.

\smallskip\noindent\emph{Full lines have at least two ordinary points.}
We establish this independently of the initial choice of $i,x$.
If a full line $L$ had $H_L=1$, then \eqref{eq:smallH} would force
$\tau=1$, $J_L=S$ and all deficient lines to meet $L$ at distinct full
points. There is a unit line $j$, since $\delta\le R+S-2<2R$.
Its intersection $z$ with $L$ is ordinary on $j$. Both points missed
by $z$ are full as $Y\subseteq L$. Their common mate $M'$ is
deficient by the first step. It meets $L$ in a full point, so
$J_{M'}=0$ and $u_{M'}\le\delta-R+1\le S-1$. Thus
$H_{M'}\ge2+S-u_{M'}\ge3$, contradicting $O_{M'}\subseteq\miss_z$.
Together with \eqref{eq:smallH} this proves the assertion about $H$.

\smallskip\noindent\emph{The two sets of ordinary points miss each other.}
Return to $i,x,M$. If $\fullmiss(x)\ge3$, Lemma~\ref{lem:intersect}
again forces the same mate for every $x'\in O_i$, so
$O_M\subseteq\miss_{x'}$ for all of them.
If $\fullmiss(x)=2$, then $O_M=\miss_x\setminus Y$,
$H_M=2$, $\tau=1$ and $\epsilon_M=0$. Take $y\in O_M$.
Suppose the only full point missed by $y$ is $x$. Its other $h$
missed points are deficient, so \eqref{eq:clean} gives $k-1$ clean
lines through $y$ other than $M$. Their mates all contain $x$.
None is clean, since a clean line through $x$ has mate $M$, whereas
each of the $k-1$ lines meets $M$.

A full line $L$ through $x$ cannot be the mate of two such lines.
Every point of $O_L$ misses just one point, which must then be their
intersection $y$. Since $H_L\ge2$, the point $y$ would miss at
least two full points, contrary to our supposition. There are at most
$S-J_i-|\miss_x\cap Y|=S-J_i-t+1$ unclean full lines through $x$.
The only deficient line through $x$ is $i$, avoided by at most
$t+|\miss_y\cap i|\le t+1+J_i$ lines through $y$. The sum is at most
$S+2<k-1$, a contradiction.
Thus each $y\in O_M$ misses at least two full points, and its common
mate is deficient and contains $x$, hence is $i$. We have proved
$O_i\subseteq\miss_y$. In both cases all pairs across $O_i,O_M$ are
noncollinear, and the clean lines from each set avoid the opposite line.

\smallskip\noindent\emph{Summing the costs.}
Interchange the two lines if needed so that $(J_i,t)\le(J_M,h)$
lexicographically. Put $L_0=k-t-h$ and fix $y\in O_M$.
At least $L_0-J_i-2$ full points $w$ in $i\setminus M$ are collinear
with $y$, since at most $h+1$ are missed. For each,
\[
 F_w-t\ge d_0-t-2+J_M\ge1+J_i
\]
by \eqref{eq:matecost}. The last inequality is immediate for
$t\le d_0-3$. If $t=d_0-2$ then $h=1$ and $J_M>J_i$.
Also $L_0-J_i\ge d_0-h\ge3$ unless $h=d_0-2$. In that case $t=1$,
$J_i\le J_M\le S-h\le1$, so $L_0-J_i=S+1-J_i\ge S\ge h\ge3$.
The lines counted outside $i$ are distinct across the points $w$ and
exclude $M$. Thus
\[
 L_0-3\ge\delta-t-h\ge(L_0-J_i-2)(1+J_i)
 =L_0-2+J_i(L_0-J_i-3)\ge L_0-2 .
\]
This contradiction proves the lemma.
\end{proof}
\begin{lemma}\label{lem:tags}
No full point is missed by every ordinary point of a line.
Two distinct clean lines cannot have the same mate.
\end{lemma}
\begin{proof}
We count a putative pair $(i,p)$ with $p\in C_i$ full in two ways.
It uses a pair of deficient lines, but also forces many more such
pairs $(i',p')$ through repeated mates.

If two full points on $i$ miss a full point $p$, every clean line
through $p$ avoids $i$. Indeed its mate must contain both points.
Call $(i,p)$ a tag if $p$ is full and belongs to $C_i$.
By Lemma~\ref{lem:few} each line occurs at most once. Each $p$
lies on at least $k-a_p-S\ge \tau$ clean lines, so it too occurs at most
once. Also $a_p\ge2$, for otherwise $p$ would be ordinary on some line
and miss at least two full points. Since $a_p\ge2$, choose two
deficient lines through each tagged point. Two distinct lines meet
in at most one point, so distinct tags give distinct unordered pairs
of deficient lines. Thus the number of tags $b$ satisfies
\begin{equation}\label{eq:tags}
 b\le\binom R2 .
\end{equation}

Fix a tag $(i,p)$. The line $i$ cannot be clean, since at least two
lines through $p$ would avoid it by \eqref{eq:avoid}. Hence
$\epsilon=\epsilon_i\le S-1$. Each $x\in O_i$ misses $p$ and
$u_i$ deficient points. It supplies at least $k-1-\epsilon$ clean
lines other than $i$, all with mates through $p$. For fixed $x$
their mates are distinct. Indeed, if two clean lines have common
mate $M$, each ordinary point on $M$ misses a full point on each
line. By Lemma~\ref{lem:few} this must be the same point, their
intersection. If this were $x$, it would miss all of $O_M$, impossible.
For lines from different $x$ the same argument shows that any repeated
mate is itself a tagged line.

Let $m$ count the repeated mates and put $H=H_i$. The $H$ families
of clean lines are disjoint, and a mate occurs at most $H$ times. Thus
\[
 H(k-1-\epsilon)\le k+(H-1)m,\qquad
 m\ge k-1-\epsilon-\left\lfloor\frac{1+\epsilon}{H-1}\right\rfloor .
\]
If $\tau\ge2$ then $H\ge2+\epsilon$ and $m\ge k-S-1\ge R+1$.
If $\tau=1$ then $H\ge\max(2,1+\epsilon)$, so the floor is at most
two and $m\ge k-S-2=R-1$, with $R\ge4$.
Write $m_0=R+1$ or $R-1$, respectively. Each tagged point lies on
at least $m_0$ tagged lines. Counting pairs gives
$b\binom{m_0}{2}\le\binom b2$. If $b>0$, then
$b\ge m_0(m_0-1)+1>\binom R2$, contradicting \eqref{eq:tags}.
The argument for a common mate now excludes it altogether.
\end{proof}

\begin{lemma}\label{lem:exact}
For $i\in X$, $C_i\subseteq Y$ and $|C_i|=u_i$.
\end{lemma}
\begin{proof}
The inclusion follows from Lemma~\ref{lem:tags}. Write $t=u_i\le S$.
There are two possible discrepancies in size. The exception left
open by Lemma~\ref{lem:intersect} could make $C_i$ too small.
Identical missed sets could make it one point too large.

\smallskip\noindent\emph{The lower bound.}
Here $t=1$, $w_i=k-4$, $E_i=0$, forcing $R=\delta=k-3$,
$S\le2$, $H_i=k-1$ and $M_i=4$. Each missed pair meets all four
full avoiders. If two pairs were disjoint, their four cross pairs
would determine the four different avoiders. No three could be
concurrent, since two would share an endpoint and a third through
it would repeat one of the cross pairs. Every missed pair must
therefore consist of two intersections among at most six.

By Lemma~\ref{lem:few} each of the disjoint pairs uses a deficient
point. Thus $S=2$. These two deficient points together cover only
three avoiders, since they share one. Each missed pair therefore has
exactly one full point. A repeated full point $p$ would have at least
$k-a_p-S\ge \tau+1$ clean lines through it (as $p\notin i$), all with
mate $i$, contradicting Lemma~\ref{lem:tags}. Thus the $k-1$
ordinary points give $k-1$ distinct full points among at most six
intersections of the four avoiders. This forces $k-1\le6$, contrary
to $k\ge8$. Hence the pairs meet pairwise.
If their common intersection were empty, two pairs $\{a,b\}$ and
$\{a,c\}$ would force the pair $\{b,c\}$ by considering a pair
omitting $a$. Every full avoider would contain two of $a,b,c$,
giving at most three such lines. This contradicts $M_i=4$ and
establishes $|C_i|\ge t$ in all cases.

\smallskip\noindent\emph{Excluding the extra point.}
Suppose $|C_i|=t+1$. Then $\miss_x=C_i$ for all $x\in O_i$,
$\epsilon=\epsilon_i\ge1$, and each $x$ supplies at least
$k-\epsilon$ clean lines other than $i$. Fix $y\in O_i$.
The mates $M$ from all the other $x$ are distinct. Each avoids a
line through $x$, so $x\notin M$ and $M\ne i$. Also $y\notin M$.
For deficient $M$ this follows from ordinariness. For full $M$,
\eqref{eq:avoid} gives $M\cap\miss_x\ne\varnothing$ and
$\miss_x=\miss_y$.

The count \eqref{eq:lambda} is equal at $x$ and $y$. Thus a full
line through $y$ other than $i$ avoids $M$. It cannot be clean,
by uniqueness of mates across clean lines. There are at most
$\epsilon-1$ such unclean lines through $y$ and their $E$-values
sum to at most $\delta$. Counting all their avoiders yields
\[
 (H_i-1)(k-\epsilon)\le\epsilon-1+\delta .
\]
But $H_i-1\ge1+\epsilon$ and $1\le\epsilon\le S-1$, so
\[
 (1+\epsilon)(k-\epsilon)-\epsilon
 =2k-3+(\epsilon-1)(k-3-\epsilon)>\delta-1 .
\]
This excludes the extra point.
\end{proof}

\begin{prop}[Small support]\label{prop:small}
Assume both degree bounds, $1\le\delta\le\dd$, $R\ge S$, $R+S<k$
and \eqref{eq:D}. A regular completion exists.
\end{prop}
\begin{proof}
For a pair of rows we count intersections that appear when either
row is enlarged. Lines through a single ordinary point of the first
row account for the available places on the second.

Set $Q_i=C_i$ on deficient lines and $Q_i=\varnothing$ otherwise.
By Lemma~\ref{lem:exact}, $\widehat i=i\cup Q_i$ has size $k$.
Fix a deficient $j$. At most one full line avoiding $j$ misses $Q_j$.
Indeed, two would meet every $\miss_x$, $x\in O_j$, in its sole
point outside $Q_j$. Their intersection would enlarge $C_j$.
Call this exceptional line $m_j$ if it exists.

Take $i\ne j$. If $i=m_j$ it stays disjoint from $\widehat j$.
Otherwise choose $x\in O_i$ off $m_j$ using $H_i\ge2$, ignoring
this restriction if there is no $m_j$. Then $x\notin j\cup Q_j$.
Every line through $x$ other than $i$ avoiding $j$ is full and
meets $Q_j$. It cannot use a point of $Q_j\cap i$ since the join
would be $i$, or one of $Q_j\cap Q_i$ since $Q_i\subseteq\miss_x$.
Distinct such lines therefore use different points of
$Q_j\setminus\widehat i$. By \eqref{eq:avoid},
\[
 u_j+|Q_i\cap j|\le u_j+|\miss_x\cap j|
 \le\ind{i\cap j=\varnothing}+u_j-|Q_j\cap\widehat i| .
\]
Hence $|\widehat i\cap\widehat j|\le1$. Two full lines were unchanged.
Finally, if a point now has degree $c$, its lines use $c(k-1)$
different other points. Thus $c(k-1)\le n-1=k(k-1)+1$, so $c\le k$.
The sum of the degrees is $nk$, proving regularity.
\end{proof}

\section{Connectors and ordinary points at large support}\label{sec:large-local}

An insertion lowers the deficit. If no insertion is possible,
we seek an exchange that lowers $R+S$. Suppose we have neither. Our hypotheses for this section and the next are
\begin{equation}\label{eq:large}
 1\le\delta\le\dd,\quad R\ge S,\quad R+S\ge k,\quad
 \text{saturation},\quad\eqref{eq:D},\quad\eqref{eq:U}.
\end{equation}
In particular $R\ge4$ and $S\ge3$, since $R\le\dd$.
In Section~\ref{sec:small} the size of the support guaranteed
ordinary points. Here we must find them by a different count.
First we study one blank, in either orientation and without using
the row condition. We then show that every deficient line has an
ordinary point. The unit lines will be decisive because an ordinary
point on such a line misses just two points.

For a blank $(i,p)$ put $t=u_i$, $v=v_p$, $j=\kappa(i,p)$.
Let $f=f(i,p)$ and $r=r(i,p)$ count the deficient and full lines,
respectively, through $p$ avoiding $i$.
The lines through $p$ either meet $i$ or avoid it, so
\[
 k=v+j+f+r,\qquad c=k-r=v+j+f.
\]
Write $D_i$ for the sum of the deficits of the other deficient lines
meeting $i$, and $W_i$ for the sum on those avoiding it. Thus
$\delta=t+D_i+W_i$. Put $\sigma=\dd-\delta\ge0$.

\begin{lemma}\label{lem:links}
Assume $1\le\delta\le\dd$ and $j\ge1$. For a connector $y$ with
$z=y\cap i$ we have
\begin{align}
 \sum_{b\in y\setminus i}(k-t-v_b-\kappa(i,b))
    &\le 1+E_i+t u_y ,\label{eq:V}\\
 v v_z&\ge 2+\sigma-v-j+\sum_{h:\,p,z\notin h}u_h ,\label{eq:dual}\\
 r(1+v_z)&\le1+(k-1)v_z+F_z,\label{eq:cap}\\
 j(r-1-t)&\le(c-1)E_i+D_i .\label{eq:capsum}
\end{align}
Each summand in \eqref{eq:V} is at least $-\min(t,v_b)$.
If $v=0$ and $j=2$, then $\delta=\dd$ and every deficient line
other than $i$ contains $p$.
\end{lemma}

\begin{proof}
The first two inequalities count avoiders along a connector and
then interchange points and lines. The last two count the points
that its intersection $z$ misses on those avoiders.

At $b\in y\setminus i$ there are $k-v_b-\kappa(i,b)$ lines avoiding
$i$. None is counted at two points of $y$, so their sum is at most
$1+(k-1)t+E_i$. Subtract $t(k-u_y-1)$ to obtain \eqref{eq:V}.
The bound on negative terms follows from
$\kappa(i,b)\le\min(k-t,k-v_b)$.

Apply \eqref{eq:V} in the dual array with base point $p$ and
connector $z$. Isolating the summand for $i$ gives
\[
 k-t-v-j\le 1+F_p+v v_z+
 \sum_{\substack{h\ni z,\ p\notin h\\h\ne i}}\min(v,u_h).
\]
The sum with $u_h$ in place of the minimum, together with $F_p$,
is $\delta-t-\sum_{h:\,p,z\notin h}u_h$, proving \eqref{eq:dual}.
For $v=0$ the minimum terms vanish, so $j=2$ forces
$F_p=\dd-t$.

Each of the $r$ full avoiders through $p$ contains at least $1+v_z$
points missed by $z$, since the line $i$ through $z$ avoids it.
These missed points are different from $p$ and hence distinct across
the avoiders. This proves \eqref{eq:cap}, the local bound also used
in \cite[Lemma 2.2]{Yan}. Rearrange it as
$r-1-t\le(c-1)v_z+F_z-t$ and sum over the $j$ intersections,
using $\sum_z(F_z-t)\le D_i$.
\end{proof}

\begin{lemma}[Unit deficits]\label{lem:unit}
Suppose $1\le\delta\le\dd$, the array is saturated and
\eqref{eq:U} holds. If $v_p=1$ or $u_i=1$, then every such
blank $(i,p)$ has at least two connectors.
\end{lemma}
\begin{proof}
A single connector would force equality in the count of missed
points below. We use the resulting restriction twice, once on
each side of the array.

By symmetry suppose $v_p=1$ and there is just one connector $y$
meeting $i$ in $z$. Then $v_z=0$ by \eqref{eq:U}. Count the
points missed by $p$ on the lines through $z$ other than $y$.
These sets are disjoint, and $\kappa(h,p)\le k-1$, so
\begin{align*}
 k+F_p=|\miss_p|
 &\ge k-u_i-1+\sum_{h\ni z,\ h\ne i,y}(1-u_h)\\
 &\ge k-u_i-1+(k-2)-(\dd-u_i-F_p)=k+F_p .
\end{align*}
Consequently $\delta=\dd$, every deficient line contains $p$ or
$z$, and each of the $k-2$ lines $h$ in the sum meets all $k-1$
lines through $p$. This observation has a dual version.

At least one such $h$ has $E_h=0$, since $z$ is full and $S\le k-3$.
It meets all other deficient lines and has $u_h\le1$.
If it is full, it contains exactly one point $x$ missed by $p$.
This point differs from $z$ and lies on no deficient line, as all
deficient lines pass through $z$ or $p$. Thus $\miss_x=\{p\}$.
The unique line avoiding $h$ is full, so it must contain $p$,
contradicting the observation.

It remains that $u_h=1$. Each line $\lambda\ne y$ through $p$ meets
the $k-2$ lines of the sum at distinct points, hence $u_\lambda\le1$.
At least one such $\lambda$ is full. Its intersection $x$ with $h$
is ordinary on $h$, so $|\miss_x|=2$. The $k$ lines avoiding $h$
are all full and meet $\miss_x$. Some $b\in\miss_x$ is on at least
$k/2$ of them. For each connector from $b$ to $h$, its intersection
$a$ with $h$ is full and \eqref{eq:cap} gives $1+F_a\ge k/2$.
If $a\ne z$ then $a$ is on one of the lines $\lambda$ through $p$,
and $F_a=u_h+u_\lambda\le2$, impossible. Hence saturation gives one
connector $L$, through $z$. The dual observation at $(h,b)$ puts all
deficient points on $h$ or $L$. Since $E_h=0$, they all lie on $L$,
including $p$. Thus $L=y$. All $k-2$ lines in the original sum now
have $E=0$ since they meet $y$ only at $z$. At least one is full,
a case already excluded.
\end{proof}

\subsection{Finding ordinary points}
For a deficient line $i$ and $x\in O_i$ call the $t+1$ points of
$\miss_x$ its \emph{partners}. Each full avoider meets this set, so
\begin{equation}\label{eq:cover}
 M_i\le\sum_{p\in\miss_x} r(i,p).
\end{equation}
Choose a partner maximizing $r$. Subtracting $(t+1)^2$ from the
bound $(t+1)r\ge M_i$ and using $k-3=t+D_i+W_i+\sigma$ gives
\begin{equation}\label{eq:maxpart}
 (t+1)(r-t-1)\ge tD_i+E_i+tW_i-w_i+t\sigma .
\end{equation}
If $E_i>0$ this gives $r>t+1+D_i/2$. At a full intersection $z$,
\eqref{eq:cap} gives $F_z-t>D_i/2$. Thus at most one such
intersection is full. These observations apply also in the dual,
provided an ordinary point in that orientation has been found.

\begin{lemma}\label{lem:ordinary}
Under \eqref{eq:large} every deficient line has an ordinary point.
\end{lemma}
\begin{proof}
If a line has no ordinary point, each of its full points requires
another deficient line. The remaining lines will have too little
total deficit to account for the deficient points as well.

\smallskip\noindent\emph{The deficit left over.}
Suppose $i$ has none. Put $t=u_i$, $J=J_i$, $E=E_i$ and
$L=k-t-J$. Partition the other deficient lines into $\mathcal F$,
those meeting $i$ at a full point, and $\mathcal O$, the rest.
At least $L$ lines are in $\mathcal F$, so the total deficit
$D_{\mathcal O}$ on $\mathcal O$ satisfies
\[
 D_{\mathcal O}\le\dd-t-L=J-3 .
\]
At $x\in i\cap Y$ write $e_x=v_x$ and let $b_x$ count other
deficient lines through $x$. Put $B_*=\sum_x b_x\le D_{\mathcal O}$.
The other $S-1$ deficient points each contribute at least one to
$\delta$. For the last inequality we use $t+J\le S$ from \eqref{eq:D}
and $L=k-t-J$. Thus
\begin{equation}\label{eq:ex}
 e_x\le\delta-(S-1)\le\dd-S+1\le L-2 .
\end{equation}

\smallskip\noindent\emph{Assigning a line to each deficient point.}
For each deficient $x$ on $i$ we use the dual of the partner count
to find a deficient line $y$ off $x$ with few connectors to $x$.
There are at least
$k-e_x-1-b_x-(\dd-E)=2+E-e_x-b_x\ge4$
full lines through $x$ containing no other deficient point. Indeed
there are at most $\dd-E$ deficient points off $i$, and the final
bound uses $E-e_x\ge J-1$ and $b_x\le J-3$. These full lines
are ordinary points on the dual line $x$. Fix one of these lines for
each $x$. Among its partners in the dual array choose a line $y$
maximizing the dual $r$. As a dual partner, $y$ is disjoint from
the selected line through $x$, so $x\notin y$.
Since $F_x\ge t>0$, the dual form of \eqref{eq:maxpart} and the
intersection bound following it show that at most one full line
through $x$ meets $y$. Put $\eta_y=\ind{y\cap i=\varnothing}$.
The line $i$ itself is available only if $\eta_y=0$. Thus
\begin{equation}\label{eq:assign}
 \kappa(y,x)\le b_x+2-\eta_y .
\end{equation}
If $y$ is full then
$k-e_x-\kappa(y,x)\le1+E_y\le1+\dd-e_x-(J-2)$,
because $y$ contains at most one point of $i$. This forces
$\kappa(y,x)\ge J$, contrary to \eqref{eq:assign}. Hence $y$ is
deficient.

Call $x$ exceptional if $y\in\mathcal F$. The point $z=i\cap y$
is then full. At least $L-1+B_*-b_x$ deficient lines contain neither
$x$ nor $z$, using the other full points of $i$ and the other
deficient points of $i$. Applying \eqref{eq:dual} at $(y,x)$ with
connector $i$ gives
\[
 e_x\ge L-1+B_*-2b_x .
\]
By \eqref{eq:ex}, $2b_x>B_*$. The number $m$ of exceptional points
is therefore at most one.

\smallskip\noindent\emph{Counting the excess assignments.}
Think of $u_y$ as the capacity of line $y$. We must assign at least
$J-1$ points to lines of total capacity at most $J-3$. Thus there
are at least two assignments in excess of capacity. We bound that
excess by counting lines that avoid each overloaded line.

Assign every other $x$ to its selected $y\in\mathcal O$. Let $j_y$
be its number of assignments, $B_y$ the sum of the corresponding
$b_x$, and $h_y=\max(0,j_y-u_y)$. For $h_y>0$ we claim
\begin{equation}\label{eq:excess}
 h_y(J+2)\le B_y+2j_y+2-2\eta_y .
\end{equation}
Indeed, only $i$ can be counted more than once among the lines
through the assigned points avoiding $y$. It is counted $j_y$ times
if $\eta_y=1$ and zero times otherwise. Therefore
\[
 \sum_{x\mapsto y}(k-e_x-\kappa(y,x))-\eta_y(j_y-1)
 \le1+(k-1)u_y+E_y .
\]
At least $J-j_y-1+\eta_y$ deficient points on $i$
that were not assigned to this particular $y$ lie outside $y$. Insert
$E_y\le\dd-\sum_{x\mapsto y}e_x-(J-j_y-1+\eta_y)$
and \eqref{eq:assign} to get
$h_y(k-1)\le B_y+2j_y+2-2\eta_y+\dd-J$.
Subtract $h_y(\dd-J)$ from both sides. On the left
$k-1-(\dd-J)=J+2$, and on the right
$(1-h_y)(\dd-J)\le0$. This proves \eqref{eq:excess}.

Now $J-m\le D_{\mathcal O}+H$, where $H=\sum_y h_y$. Hence
$H\ge 3-m$.
Sum \eqref{eq:excess} only over positive $h_y$, for which $j_y\ge2$.
Then $H(J+2)\le B_*+3(J-m)<4J$, so $3-m\le H\le3$.
If $H=3$, there are at most three positive terms and
$3(J+2)\le B_*+2J+6\le3J+3$, impossible.
Thus $m=1$, $H=2$, $D_{\mathcal O}=J-3$, and every $y\in\mathcal O$
has $j_y\ge u_y$ by equality in the assignment count.
Let $B_s$ be $b_x$ at the exceptional point. Among its $B_s$ other
deficient lines at most two have positive $h_y$. The rest receive
at least one assignment each outside the sum. Hence
\[
 2(J+2)\le B_*-B_s+2\bigl(J-1-\max(0,B_s-2)\bigr)+4 .
\]
This requires $2\le B_*-B_s-2\max(0,B_s-2)\le1$, since
$2B_s>B_*$. The contradiction proves the assertion.
\end{proof}
\begin{lemma}\label{lem:positive}
Under \eqref{eq:large} every unit line contains a deficient point.
For every blank $(i,p)$ with $i$ deficient one has $c\ge3$.
\end{lemma}
\begin{proof}
If a unit line contained only full points, the two partners of an
ordinary point would have to cover its full avoiders in equal shares.
We show that even this equality case is impossible.

Suppose $u_i=1$ and $E_i=0$. Put $m=k-w_i=M_i\ge4$.
Then $D_i\le m-4$. Write $j_b,r_b,f_b$ for the counts at $(i,b)$.
By Lemma~\ref{lem:unit} and \eqref{eq:capsum},
$j_b\ge2$ and $j_b(r_b-2)\le D_i$, whence $r_b\le m/2$.
Choose an ordinary point by Lemma~\ref{lem:ordinary} and let $p,p'$
be its partners. By \eqref{eq:cover} both have $r_b=m/2$,
$D_i=m-4$ and $\delta=\dd$.

If $m>4$, both have $j_b=2$. Each partner contributes the positive
term $\dd-v_b=r_b+f_b-1$ in \eqref{eq:V} on both its connectors.
Sum \eqref{eq:V} over their distinct connectors, keeping both terms
on a shared line. The line deficits sum to at most $D_i$.
Each other point occurs at most once per partner and can contribute
at worst the negative of its deficit. Hence
\[
 4\dd-2(v_p+v_{p'})\le4+D_i+2(\dd-v_p-v_{p'}),
\]
giving $2\dd\le m\le k$, impossible for $k\ge8$.

If $m=4$, all deficient lines other than $i$ are units avoiding $i$.
All $k-1$ points on $i$ are ordinary. Any point $b$ occurring as a
partner lies on two of the four full avoiders, so there are at most
six candidates. Its multiplicity is
$k-1-j_b=1+v_b+f_b$, since $r_b=2$.
Its connectors are full. In \eqref{eq:V} the term at $b$ equals
$1+f_b$ and the right side is one. Summing and bounding the negative
terms by deficits gives
\[
 j_b f_b\le\dd-v_b=j_b+f_b-1 .
\]
Hence $f_b\le1$. If $f_b=1$, equality forces every other deficient
point to give a negative term. Such a term equals $-1$, so the point
is on no avoider of $i$ and cannot be a candidate.
If a full candidate has $f_b=1$, all candidates are full and their
total multiplicity is at most $12$. Otherwise at most one candidate
has $f_b=1$, and the total is at most $6+\dd+1$. Both bounds are
less than the required $2(k-1)$.

Finally $c=v+j+f\ge3$ if $v>0$ by saturation and
Lemma~\ref{lem:unit}. If $v=0$ and $c\le2$, \eqref{eq:fullblank}
gives $j=2$, $f=0$. By Lemma~\ref{lem:links} every other deficient
line passes through $p$ and meets $i$. Thus $R-1\le2$, impossible.
\end{proof}

\section{The two partners of a unit line}\label{sec:large-pairs}

Continue under \eqref{eq:large}. Recall that the partners of
$x\in O_i$ are the points of $\miss_x$. Fixing $i$, write $r_p$ for
the number of full lines through $p$ avoiding $i$, $f_p$ for the
deficient ones and $j_p$ for the connectors. A partner with large
$r_p$ belongs to every ordinary point's missed set. On a unit line
we need both partners, even if one occurs on very few avoiders.
We first identify this pair, then show that both its points must
be deficient. Comparing the resulting constraints on three unit
lines will contradict \eqref{eq:large}.

\begin{lemma}\label{lem:partners}
For $i\in X$, $t=u_i$, and $x\in O_i$, at least $t$ partners satisfy
$r>t+1+D_i/2$. Each belongs to every $\miss_{x'}$ with $x'\in O_i$
and has $j\le J_i+1$.
If $t=1$, the whole pair $\miss_x=\{p,p'\}$ is independent of $x$.
With $r_p\ge r_{p'}$ we have $r_p\ge3$, $r_{p'}\ge2$.
The connectors for these two points together meet $i$ in at most
one full point, and $2\le j_p,j_{p'}\le J_i+1$.
\end{lemma}
\begin{proof}
\emph{Partners on many full avoiders.}
Put $J=J_i$, $E=E_i$, $w=w_i$, $D=D_i$. If two partners fail the
strict inequality, \eqref{eq:cover} and Lemma~\ref{lem:positive}
give
\[
 M_i\le(t-1)(k-3)+2(t+1)+D.
\]
Using $D\le\dd-t-w$, the actual $M_i$ exceeds this bound by at least
$t-1+E$. This is positive even for $t=1$, since every unit line
contains a deficient point by Lemma~\ref{lem:positive}.
If a selected partner were absent from
$\miss_{x'}$, its $r>t+1$ full avoiders could not all meet this
set of size $t+1$. As after \eqref{eq:maxpart}, at most one full
intersection is possible for the selected partner.

\smallskip\noindent\emph{Forcing the second partner.}
Now $t=1$. Write $m=M_i=k+E-w\ge4+E$ and choose $p$ with the
larger $r$. Then $r_p+r_{p'}\ge m$, $r_p\ge3$, and $p$ is common.
Set
\[
 \rho=m-r_p=E+c_p-w\le r_{p'},\qquad
 \omega=\sigma+\sum_{L\in X:\,L\cap i=\varnothing}(u_L-1).
\]
The number $\rho$ counts the full lines avoiding $i$ that do not
contain $p$. Each must contain the second partner of every ordinary
point of $i$. Thus \emph{it suffices to prove $\rho\ge2$} for the
common-pair assertion. Two such lines determine that partner uniquely.

Here $\omega=\sigma+W_i-w_i$ counts the unused deficit allowance and the deficit above
one on each deficient avoider, so $D=\dd-1-w-\omega$. Let $D_0$ be the
part of $D$ from lines that do not contain $p$. We will show
\begin{equation}\label{eq:rho}
 D_0\le \rho-1-\ind{w>0}.
\end{equation}
For $b=p,p'$ put $s_b=k-1-v_b-j_b=r_b+f_b-1$.
Let $N_-$ count negative terms other than the term at $p$ in
\eqref{eq:V} over all its connectors. Each is $-1$, at a deficient
point lying on no avoider of $i$. No such point is counted twice.
Put
\[
 \xi=s_p-1-E=k-w-\rho+f_p-2,\qquad
 \gamma=\dd-E-v_p-N_-\ge\sigma.
\]
If $\gamma=0$, every deficient point outside $i$ other than $p$
occurs in a negative term. For arbitrary $\gamma$, summing
\eqref{eq:V} over the connectors through $p$ gives
\[
 j_p\xi\le D-D_0+N_-=D-D_0+\xi+j_p-1-\gamma .
\]
Moving the terms in $\xi$ to the left gives
\[
 (j_p-1)(\xi-1)\le D-D_0-\gamma .
\]
Separate one copy of $\xi-1$ on the left and substitute
$\xi-1=D+1+\omega+f_p-\rho$ in that copy. The $D$ terms cancel, leaving
\begin{equation}\label{eq:rho0}
 D_0+\gamma+\omega+f_p+(j_p-2)(\xi-1)\le\rho-1 .
\end{equation}
When $w>0$ one has $\gamma+\omega+f_p\ge1$. Otherwise every deficient
avoider is a unit, misses $p$, and contains no deficient point, contrary
to Lemma~\ref{lem:positive}. Thus for $\xi\ge1$, \eqref{eq:rho}
follows from \eqref{eq:rho0} and $j_p\ge2$. For $\xi\le0$ use
$D_0\le D=\xi+\rho-2-\omega-f_p\le\rho-2$.

If $w=0$, then $\rho=E+c_p\ge4$. Otherwise \eqref{eq:rho} gives
$\rho\ge2$. This proves that the pair is common and that
$r_{p'}\ge \rho\ge2$.

\smallskip\noindent\emph{Where the connectors meet the unit line.}
If $p,p'$ use different full intersections $z,z'$, then
\[
 k+E-w\le r_p+r_{p'}\le2+F_z+F_{z'}\le3+\dd-w=k-w
\]
by \eqref{eq:cap}, impossible. The only remaining way to use two
full points is for $p$ to use none and $p'$ to use at least two.
Each such $z$ is nonordinary since it is collinear with $p'$.
Thus $F_z-1\ge\max(1,r_{p'}-2)$. The deficits outside $i$ here
are disjoint for different $z$ and contribute to $D_0$. Hence
\[
 2\max(1,\rho-2)\le D_0\le\rho-1-\ind{w>0}.
\]
For $\rho=2,3$ we have $w>0$, and for $\rho\ge4$ the left side
exceeds $\rho-1$. This proves the intersection bound. The lower
bounds on $j_p,j_{p'}$ follow from Lemma~\ref{lem:unit}.
\end{proof}

\paragraph{How many unit lines are available?}
Put $\alpha=\dd-R$ and let $U_1$ be the number of unit lines.
Counting the deficit above one on each deficient line gives
\begin{equation}\label{eq:units}
 R-U_1\le\alpha,\qquad U_1\ge R-\alpha\ge R-S+3\ge3.
\end{equation}

\begin{lemma}\label{lem:one}
If $i$ is deficient and $x\in O_i$, then $\fullmiss(x)\le1$.
\end{lemma}
\begin{proof}
Two full partners would again force a common mate. The bound on
the total deficit then leaves too few lines through $x$ that can
avoid this mate.

Write $t=u_i$, $J=J_i$ and $\nu=|\miss_x\cap Y|$. If two partners
are full, one of the $t$ partners selected by Lemma~\ref{lem:partners}
is full. For this partner $j\le J+1$ by Lemma~\ref{lem:partners}
and $j\ge2$ by \eqref{eq:fullblank}. In fact $J+\nu\ge2$.
Otherwise $J=1$,
$\nu=0$, and there are two full partners with $j=2$, using the
unit-line assertion if $t=1$. Both must lie on every deficient line
other than $i$ by Lemma~\ref{lem:links}, impossible as $R\ge4$.

All clean lines through $x$ other than $i$ then have the same mate
$M$ through two full partners. By \eqref{eq:clean} they number at
least $k+1-S\ge\alpha+4$. Yet \eqref{eq:lambda} gives at most
$u_M+t+1\le\alpha+3$, since $M$ meets $i$ at most once and
$t+u_M\le\dd-(R-2)$ if $M$ is deficient, while $t\le\alpha+1$
otherwise.
\end{proof}
For a unit line $i$ denote its common pair by $P_i^*$ and set
\[
 n_i=|P_i^*\cap Y|\in\{1,2\},\qquad
 P_i^{\rm full}=P_i^*\setminus Y,\qquad Y_i^{\rm rem}=Y\setminus(i\cup P_i^*).
\]
Thus $P_i^{\rm full}$ consists of the full partners, while
$Y_i^{\rm rem}$ consists of the deficient points off $i$ that are
not partners. We will use the following restriction on deficient mates. Suppose $x\in O_i$
is collinear with an ordinary point $z$ of another deficient line
$M$. Every clean line through $x$ with mate $M$ meets $\miss_z$ in
a full point different from $x$. By Lemma~\ref{lem:one} this point is
unique, so at most one such clean line exists. If $M$ is a unit with
$n_M=2$, there is none.

\begin{lemma}\label{lem:comparison}
For distinct unit lines $i,M$, write $\theta=1$ if they meet at a full
point, and $0$ otherwise. Then
\begin{equation}\label{eq:compare}
 J_i+n_i+J_M+n_M+\theta+|M\cap P_i^{\rm full}|\le S+2 .
\end{equation}
Every unit line has $n_i=2$.
\end{lemma}
\begin{proof}
We first restrict the location of a possible full partner. This
lets us compare two unit lines without any assumption on their
partners. We then return to a line with a full partner and use the
comparison to rule it out.

\smallskip\noindent\emph{Step 1. A full partner cannot be ordinary on a deficient line.}
Suppose for this step that $n_i=1$ and write $P_i^*=\{p,p'\}$ with $p$
full. Set $J=J_i$, $j=j_p\le J+1$. The $k-1-j$ points of $i$
missed by $p$ give
\begin{equation}\label{eq:Fp}
 F_p\ge k-2-j=\dd+1-j,\qquad a_p\ge R+1-j ,
\end{equation}
since $F_p\le\alpha+a_p$. The other deficient lines not through $p$
have total deficit at most $j-2$. Lines through $p$ use at most one
full intersection on $i$, so
\begin{equation}\label{eq:H}
 H_i\ge k-1-J-1-(j-2)=k-J-j .
\end{equation}
If $a_p\le1$, then $R\le j\le J+1\le S\le R$ as $p'$ is off $i$.
Therefore $a_p=1$ and $j=S=J+1$. The full point $p$ is ordinary
on a deficient line. At most one of the $j$ intersections on $i$
is full by Lemma~\ref{lem:partners}. All $J$ deficient points of $i$
are therefore collinear with $p$. The $k-1-S\ge2$ points of $i$
missed by $p$ are all full, contradicting Lemma~\ref{lem:one}.

\smallskip\noindent\emph{Step 2. Comparison of arbitrary unit lines.}
We now drop the assumption $n_i=1$. For either value of $n_i$,
every $x\in O_i$ is collinear with every ordinary point of any other
deficient line. Otherwise that ordinary point would be a full
partner of $i$, contrary to Step~1.

For a second unit line $M$ we now have
\[
 \lambda_x(M)=|M\cap(i\cup P_i^*)|
 =J_M-|M\cap Y_i^{\rm rem}|+\theta+|M\cap P_i^{\rm full}|.
\]
Among these avoiders at most $2-n_M$ are clean by the preceding
restriction. Each other one needs a distinct point of $Y_i^{\rm rem}\setminus M$.
This proves \eqref{eq:compare}.

\smallskip\noindent\emph{Step 3. Exclusion of a single deficient partner.}
Suppose some unit line has $n_i=1$ and choose such an $i$ minimizing
$J_i$. As in Step~1, write $P_i^*=\{p,p'\}$ with $p$ full, and set
$J=J_i$ and $j=j_p$. Fix $x\in O_i$. At least $k-S+J$ clean lines through $x$ have
mates through $p$. Let $m$ count those whose mate is full, with
multiplicities. For a full mate $M$, \eqref{eq:lambda} gives
$\lambda_x(M)=\ind{M\cap i\ne\varnothing}+\ind{p'\in M}$.
Consequently $m\le j+1$. We also have
\begin{equation}\label{eq:repeat}
 m(H_i-1)\le\dd .
\end{equation}
Indeed, if $M$ occurs $\mu$ times, every $x'\in O_i$ lies off $M$
since it misses $p$, and $\lambda_{x'}(M)=\lambda_x(M)\ge\mu$.
The lines counted at different $x'$ are distinct because $i$ is
excluded. Hence $1+E_M\ge\mu H_i$, giving
$E_M\ge\mu(H_i-1)$. Distinct full mates share only the full point
$p$, so their $E$-values sum to at most $\delta$.

Nonunit deficient mates account for at most $R-U_1\le\alpha$ of the
clean lines. Since
$k-S+J\ge\alpha+3+J>\alpha+j+1$, there is a unit line $M$
through $p$ with $n_M=1$. For each such $M$, its full partner $b$
is distinct from $p$. By \eqref{eq:Fp} and the fact that at most one
line contains both points, with deficit at most $\alpha+1$,
\[
 2\dd-J-J_M\le F_p+F_b\le\dd+\alpha+1.
\]
Together with \eqref{eq:compare}, in which $p\in M\cap P_i^{\rm full}$, this
gives $R-1\le J+J_M\le S-1$. Hence $R=S\ge4$ and
$J_M=S-1-J\ge J$, so $S\ge2J+1$.
These lines $M$ meet at $p$ and have disjoint sets of deficient points.
Each uses at least $(S-1)/2>S/3$ of them, so there are at most two.
Each can serve once. Therefore $m\ge k-S+J-\alpha-2\ge J+1$.
By \eqref{eq:H} and \eqref{eq:repeat},
\[
 \dd\ge m(H_i-1)\ge(J+1)(\dd+1-2J)
 =\dd+1+J(\dd-2J-1)\ge\dd+1 ,
\]
as $\dd\ge S\ge2J+1$. This proves the lemma.
\end{proof}
\begin{prop}[Large support]\label{prop:large}
Under the degree bound, $1\le\delta\le\dd$, $R\ge S$,
$R+S\ge k$ and \eqref{eq:D}, a saturated array must violate
\eqref{eq:U}.
\end{prop}
\begin{proof}
We count full connectors to the two partners in opposite directions.
The clean lines require many connectors. Each connector in turn
requires negative terms in \eqref{eq:V}, and there are few points
that can supply them.

\smallskip\noindent\emph{A lower bound from clean lines.}
Assume \eqref{eq:large}. Choose a unit line $i$ minimizing $J=J_i$
and take $x\in O_i$. By Lemma~\ref{lem:comparison}, $P_i^*=\{p,p'\}$
consists of deficient points. Put
\[
 h=|Y_i^{\rm rem}|=S-J-2,\qquad b=\sigma+\sum_{z\in Y_i^{\rm rem}}v_z .
\]
Applying \eqref{eq:compare} with any other unit gives $h\ge J$.
Let $l_p,l_{p'}$ count the full connectors for $p,p'$.
At least $k-1-h$ clean lines pass through $x$ by \eqref{eq:clean},
of which at most $R-U_1$ have deficient mates. Indeed, the ordinariness
and collinearity argument of Lemma~\ref{lem:comparison} rules out
every unit mate since $n_M=2$ and allows each nonunit deficient mate
at most once. A full mate $M$ meeting
$i$ can occur at most $|M\cap P_i^*|$ times by \eqref{eq:lambda}.
A full mate avoiding $i$ must contain both partners and can occur only
once. There is at most one such line. Hence
\begin{equation}\label{eq:suml}
 l_p+l_{p'}\ge k-2-h-(R-U_1)=\alpha+U_1+1-h\ge J+3 ,
\end{equation}
using $\alpha+U_1\ge R\ge S$.

\smallskip\noindent\emph{An upper bound from the remaining deficient points.}
In \eqref{eq:V} on a full connector through $p$ the term at $p$
exceeds the right side by
\[
 \xi_p=k-2-v_p-j_p-E_i=b+v_{p'}+1-j_p\ge h-J+1 .
\]
The same bound holds for $p'$. If the connector also contains $p'$,
the term at $p'$ is $r_{p'}+f_{p'}-1\ge1$ by Lemma~\ref{lem:partners}.
Full points contribute nonnegatively by Lemma~\ref{lem:links}.
The sum runs over points off $i$ and $t=1$, so every negative term
comes from $Y_i^{\rm rem}$ and equals $-1$. Distinct connectors through $p$ use
disjoint subsets of $Y_i^{\rm rem}$. Consequently
\begin{equation}\label{eq:xi}
 l_p\xi_p\le h,\qquad l_{p'}\xi_{p'}\le h,\qquad
 (J+3)(h-J+1)\le2h .
\end{equation}
The last inequality reads $(J+1)(h-J)\le J-3$.
Thus $h=J\ge3$ and $S=2J+2$. By minimality and \eqref{eq:compare}
all units have $J$ deficient points and no two units meet at a full
point. Three units exist by \eqref{eq:units}. Their deficient point
sets have union of size at least $3J-3$, so $J\le5$.

\smallskip\noindent\emph{The equality case on all unit lines.}
Now \eqref{eq:suml}--\eqref{eq:xi} apply to every unit. If either
$\xi$ is at least two then $l_p+l_{p'}\le J+\lfloor J/2\rfloor<J+3$.
Both must be one. Since $b\ge h+\sigma$ and $j_p,j_{p'}\le J+1$,
\begin{equation}\label{eq:rigid}
 b=J,\quad \sigma=0,\quad v_p=v_{p'}=1,\quad j_p=j_{p'}=J+1.
\end{equation}
Thus all deficient points outside any unit line have deficit one.

\smallskip\noindent\emph{The final contradiction.}
We distinguish whether any point has deficit greater than one.
If $\dd=S$, then $R=S=\delta$ and all deficient lines are units.
Choose the partner $p$ with larger $r_p$. By \eqref{eq:rigid} it
uses a full intersection $z_i$ on $i$. No other unit contains $z_i$,
so $F_{z_i}=1$ and \eqref{eq:cap} gives $r_p\le2$, contrary to
Lemma~\ref{lem:partners}.

If $\dd>S$, some point $z$ has deficit greater than one. It lies on
all unit lines, so is unique, with $v_z=\dd-S+1$. Outside $z$ their
deficient point sets are disjoint. Thus
$1+U_1(J-1)\le2J+2$, forcing $U_1\le3$ for integral $U_1$ and $J\ge3$.
Equality in \eqref{eq:units} yields
$U_1=3$, $R=S$, $k=2S$, $\dd=2S-3$. The other $S-3$ deficient
lines all have deficit two.

For any unit line $i$, $E_i=S-3+J$ and $w_i\le S-3$. Hence its
larger partner count satisfies
\[
 r_p\ge\left\lceil (k+E_i-w_i)/2\right\rceil\ge S+2 .
\]
At the full intersection $z_i$, \eqref{eq:cap} gives
$F_{z_i}-1\ge r_p-2\ge S$. At least $\lceil S/2\rceil$ nonunit
deficient lines pass through $z_i$. Two units give distinct such
points since they already meet at $z$. At least
$2\lceil S/2\rceil-(S-3)\ge3$ lines would contain both points,
a contradiction.
\end{proof}

\section{When a row has too few vacancies}\label{sec:exceptions}

Assume $1\le\delta\le\dd$ and $R\ge S$. We drop saturation,
\eqref{eq:D} and \eqref{eq:U}. Call the two numerical possibilities
\begin{equation}\label{eq:exception}
 (\delta,R,S)=(k-3,1,1)\quad\text{or}\quad(k-3,2,2)
\end{equation}
the \emph{exceptions}. We now explain the origin of the triangle
in Figure~\ref{fig:split}. Starting from a row with too few vacancies,
we find two further rows forming the triangle. Once these three rows are found,
merging two points and replacing the triangle by two lines recovers
the plane. The numerical part of this argument will also tell us
when an insertion or an exchange is safe in the induction.

\begin{prop}\label{prop:shape}
If \eqref{eq:D} fails on at least one deficient row, then one of
\eqref{eq:exception} holds. There exist distinct lines $i,M,T$,
distinct points $r,p,p'$ and pairwise disjoint point sets $A_0,C_0,Z_0$
outside these three points such that
\begin{align}
 i&=\{r,p\}\cup A_0,& M&=\{r,p'\}\cup C_0,&
 T&=\{p,p'\}\cup Z_0,\label{eq:split}\\
 |A_0|&=h+1,& |C_0|&=t+1,& |Z_0|&=k-2,\nonumber
\end{align}
where $t=u_i=v_{p'}>0$, $h=u_M=v_p\ge0$ and $t+h=k-3$.
All other deficits are zero. All pairs across $A_0,C_0$ are
noncollinear, and $r$ misses all of $Z_0$. The lines through $p$
other than $i,T$ are exactly its joins to $C_0$, and those through
$p'$ other than $M,T$ are exactly its joins to $A_0$.
\end{prop}

\begin{proof}
We first associate a line to each full point of the violating row.
Counting the deficit spent at those points leaves at most one
deficient point on the row. We can then identify the associated
lines and the missing joins.

Choose a violating row $i$. Put $t=u_i$, $J=J_i$ and
$\beta=t+J-S\ge1$. Since
$t\le\delta-R+1\le k-R-2$, the number $m=k-t-J$ of full points on
$i$ is at least $R+2-S\ge2$.

\smallskip\noindent\emph{A mate for each full point.}
For any full $x\in i$ put $G_x=F_x-t$, $\nu_x=|\miss_x\cap Y|$.
Since $\nu_x\le S-J$,
\[
 \fullmiss(x)=1+t+G_x-\nu_x\ge1+\beta+G_x\ge2.
\]
Each unclean full line through $x$ uses a different deficient point
outside $i$ collinear with $x$. Thus the number $K_x$ of clean lines
through $x$ satisfies
\[
 K_x\ge k-a_x-S+J+\nu_x=k-t-a_x+\beta+\nu_x\ge2+\beta ,
\]
where $a_x-1\le\delta-t$. These lines have a common mate $M_x$
through all full points missed by $x$. It does not contain $x$.
If a full $w\in M_x\setminus i$ were collinear with $x$, then
\[
 K_x\le1+F_w\le1+\delta-t-\max(0,a_x-2)\le k-t-a_x ,
\]
a contradiction. Indeed \eqref{eq:matecost} applies, and at most
one of the $a_x-1$ other deficient lines through $x$ contains $w$.
We have proved
\begin{equation}\label{eq:mx}
 \miss_x\setminus Y=(M_x\setminus i)\setminus Y .
\end{equation}

Write temporarily $M=M_x$, $h=u_M$, $L=k-t-h$ and let $\eta$
indicate that $M$ meets $i$ at a full point. Reserving one unit of
deficit for each remaining deficient line gives $L\ge R+1$, and
$L\ge R+2$ if $h=0$. Since $J+J_M\le S+1-\eta$, counting in
\eqref{eq:mx} yields
\begin{equation}\label{eq:G}
 G_x=L-1-J_M-\eta+\nu_x
 \ge L-S-2+J+\nu_x\ge R-S-1+J+\nu_x .
\end{equation}
A deficient line other than $i$ contributes to at most one $G_x$.
Therefore
\[
 m(J-1)\le\sum_{x\in i\setminus Y}G_x\le\delta-t\le m+J-3 .
\]
For $J\ge2$ the leftmost quantity exceeds the rightmost by
$(m-1)(J-2)+1$. Hence $J\le1$, and at least $3-J\ge2$ full
points have $G_x=0$, that is, are ordinary. For these points,
\begin{equation}\label{eq:violation}
 J+\nu_x+R-S\le1,\qquad t\ge S+1-J\ge R,\qquad
 \fullmiss(x)=t+1-\nu_x\ge R+1 .
\end{equation}
In particular $R+S\le2R\le k-2$.

\smallskip\noindent\emph{At least two deficient lines.}
Suppose $R\ge2$. Then $2\le t\le k-4$.
By Lemma~\ref{lem:intersect}, each $\miss_x$ for $x\in O_i$ loses
at most one point on passage to $C_i$. By \eqref{eq:violation},
at least $R\ge2$ full points remain in $C_i$. Hence
$M_x=M$ is independent of $x\in O_i$. Were $h=0$, two ordinary
points would give at least $2(k-1-S)\ge k-1$ distinct clean lines
avoiding $M$, whereas $1+E_M\le k-2$. Thus $h>0$.

Among the at least $R+1$ full points on $M\setminus i$, at most
$R-1$ are on another deficient line. Choose an ordinary $y$ there.
It misses all of $O_i$ by \eqref{eq:mx}. The equality in
\eqref{eq:G} gives
$h+J_M=k-t-1-\eta+\nu_x\ge R+1-\eta\ge S$.
Consequently $y$ has at least $k-1-S+J_M\ge k-h-1$ clean lines,
all with mate $i$. A full $w\in i\setminus M$ collinear with $y$
would give $k-h-1\le1+F_w\le1+\delta-h\le k-h-2$ by
\eqref{eq:matecost}. Conversely all full points missed by $y$ lie
on the mate $i$. Thus the reverse of \eqref{eq:mx} holds for $y$.

The two differences contain at most $t+1$ and $h+1$ full points,
respectively. Thus
\[
 k-h-J_M-\eta\le t+1,\qquad k-t-J_i-\eta\le h+1.
\]
This gives $J_i,J_M\ge L-1-\eta$, and hence
\[
 2(R-\eta)\le2(L-1-\eta)\le J_i+J_M\le S+1-\eta .
\]
Since $2\le R$ and $S\le R$, we obtain $R=S=2$, $\eta=1$,
$L=3$, $J_i=J_M=1$ and $t+h=k-3=\delta$.

Let $r=i\cap M$ and let $p,p'$ be the respective deficient points.
Write $i,M$ as in \eqref{eq:split}. Then $A_0=O_i$, $C_0=O_M$,
of sizes $h+1,t+1$. All pairs across them are noncollinear, exhausting
the missed sets on both sides. Now $|\miss_r|=1+t+h=k-2$ and
these points are full. The remaining $k-2$ lines through $r$ are
clean and have a common mate $T$ containing $\miss_r$. Since $r$ lies on both deficient lines and $T$ avoids a line
through $r$, $T$ is full.
Since $1+E_T\ge k-2$, we have $E_T=\delta$. Thus $T$ contains
$p,p'$ and $Z_0=\miss_r$. Each point of $C_0$ is joined to $p$
because it misses only $A_0$. These distinct joins and $i,T$ give
$\deg p\ge t+3$, or $v_p\le h$. Similarly $v_{p'}\le t$.
Equality holds in both bounds by their sum, proving the two assertions
about joins.

\smallskip\noindent\emph{One deficient line.}
If $R=1$ then $S=1$, every full point on $i$ is ordinary, and
$h=0$ for every $M_x$. Now $L\ge3$ and \eqref{eq:G} forces
$L=3$, $t=k-3$, $J=\nu_x=0$ and $J_{M_x}=\eta=1$.
Thus $i$ consists of three full points, and $M_x$ contains the sole
deficient point $p'$ and a point $f(x)\in i$ distinct from $x$.
Moreover $\miss_x=M_x\setminus\{p',f(x)\}$. Equal images for two
points would give the same mate, avoiding at least $2(k-2)$ lines,
more than $1+\delta$. Hence $f$ is a three-cycle.

Name the points $a,r,p$ in cyclic order, so $f(a)=r$, $f(r)=p$,
$f(p)=a$. Take $M=M_a$, $T=M_r$, $A_0=\{a\}$, $C_0=\miss_a$
and $Z_0=\miss_r$. The two sets $C_0,Z_0$ are disjoint since
$M,T$ already meet at $p'$. Each point of $C_0$ is full and off
the sole deficient line, so misses only $a$ and is joined to $p$.
Also $p'$ joins $a$ on $M_p$. Counting degrees $k$ and $3$ at
$p,p'$ respectively exhausts their lines. This gives all the stated
data with $h=0$.
\end{proof}

\smallskip\noindent\emph{Which rows violate the condition?}
For any data as in \eqref{eq:split} with the stated deficits,
$S=1+\ind{h>0}$, $J_i=\ind{h>0}$ and $J_M=1$.
Thus $i$ violates \eqref{eq:D} exactly when $t>1$, and $M$ exactly
when $h>1$. No other row can violate it. For example,
at $q=7$ the choice $(t,h)=(1,4)$ gives a violation only at $M$,
whereas $(3,2)$ gives two. Both occur in the plane construction of
Section~\ref{sec:classes} with $a=t+1$. At $(5,0)$ the row $M$
is full and only $i$ violates \eqref{eq:D}. The merging argument
below uses the incidence data alone.

\begin{cor}\label{cor:drow}
Under the assumptions of this section, \eqref{eq:D} is equivalent
to $\delta\le RS$ and to the exclusion of both cases in
\eqref{eq:exception}. In either exception the array is saturated.
\end{cor}
\begin{proof}
Condition \eqref{eq:D} gives $\delta=\sum_{i\in X}u_i\le RS$.
Both exceptions have $\delta=k-3\ge5>RS$. The remaining implication
is Proposition~\ref{prop:shape}. Thus in either exception we have
the data \eqref{eq:split}. By \eqref{eq:fullblank} we need only
check blanks with both ends deficient. These are $(i,p')$ and, if
$h>0$, $(M,p)$. The first has $h+3$ connectors, namely $M,T$ and
the joins from $p'$ to $A_0$. The other has $t+3$ by the same count.
\end{proof}

\begin{prop}[Merging the split incidences]\label{prop:merge}
A rectangle-free array with the data of Proposition~\ref{prop:shape}
determines a projective plane of order $q$ by the following operation.
Identify $p,p'$ as $d$ and replace $i,M,T$ by the two lines
\begin{equation}\label{eq:merged}
 L_*=\{r\}\cup A_0\cup C_0,\qquad T_*=\{r,d\}\cup Z_0 .
\end{equation}
\end{prop}
\begin{proof}
The incidence changes on the special rows can be read from the
following two blocks. Each entry in a set column is repeated for all
points of that set. The two columns $p,p'$ coalesce to $d$.
\[
\begin{array}{c|ccc|ccc}
 &r&p&p'&A_0&C_0&Z_0\\ \hline
 i&1&1&0&1&0&0\\
 M&1&0&1&0&1&0\\
 T&0&1&1&0&0&1
\end{array}
\quad\longrightarrow\quad
\begin{array}{c|cc|ccc}
 &r&d&A_0&C_0&Z_0\\ \hline
 L_*&1&0&1&1&0\\
 T_*&1&1&0&0&1
\end{array}
\]
The issue is whether the identification creates a second intersection
between surviving lines. Let $\mathcal W$ be the points outside $i\cup M\cup T$.
There are $n-2k=(k-1)(k-2)$ of them. The joins from $p$ to $C_0$
and from $p'$ to $A_0$ number $k-1$ in all. Each is full and meets
the union of the three lines in just its two prescribed points,
since a further intersection would repeat a point pair. Each point
of $\mathcal W$ is full and lies on no deficient line. It misses only one
point, so is joined to at least one of $p,p'$. The joins supply
exactly $(k-1)(k-2)$ incidences in $\mathcal W$. Thus each point of $\mathcal W$ is
covered once. In particular joins from opposite families are disjoint.

After identification, lines of opposite families meet only at $d$,
and other surviving pairs of lines have gained no second intersection.
On $L_*$ each pair was either joined on a removed line or was a
noncollinear pair across $A_0,C_0$. On $T_*$ the pairs from $r$
to $Z_0$ were noncollinear, and the old joins from $p$ or $p'$ to
$r$ or $Z_0$ were removed. Pairs within $Z_0$ had join $T$.
Finally $L_*,T_*$ meet only at $r$. All degrees are $k$. In
particular $r$ loses and gains two lines and $d$ lies on the $k-1$
joins and $T_*$. We have $N$ lines and $N$ points, so the count
in Section~\ref{sec:intro} proves the plane axioms.
\end{proof}

\section{Insertion, exchange and the criterion}\label{sec:induction}

\begin{prop}\label{prop:core}
Suppose both degree bounds hold and $1\le\delta\le k-3$. The
following conditions are equivalent.
\begin{enumerate}
\item A regular completion exists.
\item The array is not saturated.
\item $\delta\le RS$.
\item Neither of the exceptions in \eqref{eq:exception} occurs.
\end{enumerate}
After orienting the array so that $R\ge S$, these conditions are
also equivalent to \eqref{eq:D}.
\end{prop}
\begin{proof}
A completion gives a permissible first insertion because $\delta>0$.
By Corollary~\ref{cor:drow} both exceptions are saturated, and the
last two conditions are equivalent to \eqref{eq:D} in the stated
orientation. It remains to complete every nonexceptional array.

\smallskip\noindent\emph{The induction parameter.}
An insertion reduces the deficit. An exchange keeps it fixed but
reduces the number of deficient objects. Both operations must
also leave us outside the two exceptions in \eqref{eq:exception}.

Use strong induction on $\delta+R+S$, allowing both orientations
and including $\delta=0$ as a separate base case. In that case the
degree bounds and degree sums imply regularity. For each positive
input transpose if necessary to arrange $R\ge S$. This preserves the
measure and both numerical exceptions. By Corollary~\ref{cor:drow},
\eqref{eq:D} holds. If $R+S<k$, Proposition~\ref{prop:small} applies.

\smallskip\noindent\emph{Insertion.}
Suppose $R+S\ge k$. If there is an addable blank, both endpoints
are deficient by \eqref{eq:fullblank} and its dual. Inserting it
preserves both degree bounds, decreases $\delta$ by one and decreases
$R+S$ by at most two. The new sum is at least $k-2>4$, excluding
both exceptions. The induction hypothesis gives a completion, which
also completes the original array.

\smallskip\noindent\emph{Exchange.}
If the array is saturated, Proposition~\ref{prop:large} gives a
failure of \eqref{eq:U}. Only now, if the second implication fails,
transpose to obtain a unique path $i,z,y,p$ with $u_i=1$ and
$u_y>0$. We no longer need $R\ge S$ during the exchange. Delete
$(y,p)$ and insert $(i,p)$. This breaks the only path obstructing
insertion, so the resulting array is rectangle-free. Line $i$ becomes
full and $y$ stays deficient, with deficit increased by one. Column
degrees and $\delta$ are unchanged. The measure drops by one and
the support sum is at least $k-1>4$. Reorienting at the next
induction step as necessary, the exchanged array has a completion.

Consider the deleted cell $(y,p)$. Immediately after the exchange
it has precisely one path. Every such path must use the new mark
$(i,p)$, since before deletion the cell was marked, and $z$ is the
only common point of $i,y$ after the exchange. The unique path
is now $y,z,i,p$. By the path-count gap following
Lemma~\ref{lem:forced} (p.~\pageref{par:gap}), the exchanged array
cannot have a completion, since $k-1-\delta\ge2$. This contradicts
induction and eliminates the saturated case. Transposing a completion
back always restores the original labels.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:criterion}]
An excessive degree precludes a completion. Once both degree bounds
hold, $0\le\delta=kn-e\le k-3$. If $\delta=0$ the array is already
regular. Otherwise apply Proposition~\ref{prop:core}, using
$\delta\le RS$ exactly when $kn\le e+RS$. In either case
Lemma~\ref{lem:forced} identifies the unique completion.
\end{proof}

At $e=P+3$ the test simplifies further under the two degree bounds.
Completion is then equivalent to $\max(R,S)\ge3$. Indeed, when
both counts are at most two, $RS\le4<k-3=\delta$. If either count
is larger, both exceptions are excluded, and
Corollary~\ref{cor:drow} gives $\delta\le RS$ after orientation.
The latter implication uses the classification of violations in
Section~\ref{sec:exceptions}.

\subsection{A single insertion under both degree bounds}
We use $\delta$ for the deficit denoted by $\Delta$ in
\cite{YanCapped}. It is the sum of the deficits on either side
separately. In the terminology of Section~\ref{sec:local}, saturation
forbids every rectangle-free insertion. Cap-terminality only forbids
those that also respect the degree bounds.

\begin{cor}[Capped insertion]\label{cor:capped}
Let $q\ge7$ and let $A$ be a capped rectangle-free array of side $n$.
If $1\le\delta\le q-3$, some blank of $A$ can be marked while
preserving rectangle-freeness and both degree bounds.
In particular, Yan's Conjecture~9.3 holds for these orders.
\end{cor}
\begin{proof}
Here $e=kn-\delta\ge P+4$ and $\delta\le k-4$.
Both exceptions in \eqref{eq:exception} have deficit $k-3$.
Proposition~\ref{prop:core} therefore gives a completion $B$.
Since $|B\setminus A|=\delta>0$, choose $x\in B\setminus A$.
The inclusion $A\cup\{x\}\subseteq B$ proves both claims about
the same original blank. In particular no capped array can be
cap-terminal when $(q-1)/3<\delta\le q-3$, as conjectured.
\end{proof}

The argument needs neither a projective plane nor a rectangular bound.
For each $1\le\delta\le q-3$, a capped rectangle-free array of side
$n$ and deficit $\delta$ exists if and only if a regular antipodal
plane of order $q$ exists. The completion $B$ gives such a plane,
and deleting any $\delta$ marks from its incidence array gives the
converse. We know of no such plane for $q\ge7$ (see the discussion
after Corollary~\ref{cor:powers}).

Yan's notation $B(q)$ for the conjectured assertion is separate
from our Theorem~\ref{thm:B}, which quantifies over all arrays.
At $\delta=0$ a capped array is already regular. At $\delta=q-2$
the type~3 arrays of Theorem~\ref{thm:classes} give cap-terminal
examples whenever a plane exists, by Corollary~\ref{cor:drow}.

\begin{remark}[The smaller orders in Yan's conjecture]\label{rem:yan-small}
For $q=4$ the interval $1<\delta\le1$ is empty.
For $q=5$ only $\delta=2$ occurs, requiring $192-2=190$ marks,
whereas Yan \cite[Theorem 1.1]{Yan32} gives $z(32)=189$.
For $q=6$ the two deficits $2,3$ require $306,305$ marks.
Excluding $305$ also excludes $306$ by deletion of a mark.
Yan's initial bound $z(44)\le303$
\cite[Theorem 1.1]{Yan44First} already does this. The revision
\cite[Section 4.1 and Theorem 1.1]{Yan44} excludes $305$ before
establishing $z(44)=302$. These two orders use external
computer-assisted results.
\end{remark}

\section{Excessive degrees and the recovery of a plane}\label{sec:long}

We now allow arbitrary degrees. A line or point of degree greater than
$k$ is called \emph{long}. We use two rectangular bounds of Davies.
Lemma~\ref{lem:dvone} suffices for Theorem~\ref{thm:A}.
Recovering a plane in Proposition~\ref{prop:long} also requires
Lemma~\ref{lem:dvtwo}.

\begin{lemma}[Davies, {\cite[Theorem 1]{Davies}}]\label{lem:dvone}
For $1\le m\le q^2$ we have $z(m,N)\le qm+q^2+1$.
\end{lemma}
\begin{proof}
The bound in the cited theorem is $\max\{(q+1)m,qm+q^2+1\}$
for $1\le m\le N$ and integer $q\ge2$. In our range the second
term is larger. The upper bound requires no plane.
\end{proof}

\newpage
\begin{lemma}\label{lem:limit}
If $e\ge P+3$ and a long object exists, then $e=P+3$.
After transposition if needed, there is a line $L$ of size $q+2$,
every other line meets it, and the transposed block obtained by
deleting $L$ and its points has $q^2$ rows, $N$ columns and
$kq^2+1$ marks.
\end{lemma}
\begin{proof}
Orient so that $L$ has length $a\ge q+2$. Each other line uses at
most one point of $L$. The remaining transposed block has $n-a\le q^2$
rows. Use Lemma~\ref{lem:dvone} for $n-a>0$, or the trivial bound
$0\le q^2+1$ for an empty block. Thus
\[
 e\le a+N+q(n-a)+q^2+1=P+3-(q-1)(a-q-2).
\]
Equality throughout gives all the assertions.
In particular, we may label each column of the transposed block by
the unique point where its original line meets $L$. The labels on
the marked columns of any one row are distinct, since two original
lines through the same point off $L$ cannot also meet on $L$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Lemma~\ref{lem:limit} gives the degree bounds. If $\delta=0$ we are
done. Otherwise $\delta\le k-4$ excludes \eqref{eq:exception}, so
Corollary~\ref{cor:drow} after orientation gives $\delta\le RS$.
Apply Theorem~\ref{thm:criterion}.
\end{proof}

\begin{lemma}[One fewer row]\label{lem:dvtwo}
We have $z(q^2-1,N)\le kq^2-q$.
\end{lemma}
\begin{proof}
For $2\le m<q^2$, Davies \cite[Theorem 2]{Davies} shows that
$z(m,N)=qm+q^2+1$ requires $q=s^2$ with $s=q^2+1-m$.
At $m=q^2-1$ we have $s=2$, so equality would give $q=4$.
Subtract one from the integral bound of Lemma~\ref{lem:dvone}.
The strict hypothesis $m<q^2$ explains why we delete a row below.
\end{proof}

\begin{lemma}\label{lem:block}
In Lemma~\ref{lem:limit}, a point $T$ off $L$ has degree $q+2$.
The $q+2$ lines $D_h$ through $T$ meet $L$ in distinct points $x_h$.
Deleting $L$, the $D_h$, the $x_h$ and $T$ leaves a $q$-regular
square $\core$ of side $q^2-1$.
\end{lemma}
\begin{proof}
The degree pattern also occurs in the proof of
\cite[Theorem 2, pp.~3--4]{Davies}. We derive it here by deleting
any one row of the transposed block. The remaining block has
$q^2-1$ rows, so Lemma~\ref{lem:dvtwo} applies. The deleted row
has length at least
$kq^2+1-(kq^2-q)=k$. The sum of the lengths forces one row of
length $k+1$ and all others of length $k$.

A column of this block has degree at most $k$, since rows through it
use disjoint sets of at least $q$ other columns and $N-1=qk$.
Equality would make all those rows of length $k$ and cover every
other column. The exceptional row would avoid the column and have
to meet these $k$ rows in $k+1$ different columns, impossible.
Thus all column degrees are at most $q$.

Delete the exceptional row and its $q+2$ marked columns. This leaves
$q^2-1$ rows and $N-(q+2)=q^2-1$ columns. Each surviving row loses
at most one mark, so its degree is at least $q$. Each column still
has degree at most $q$. The two degree sums agree, forcing every
degree to equal $q$. In particular each surviving row lost exactly
one mark.

Transposing back gives $\core$. The exceptional row represents a
point $T$ off $L$ and its marked columns represent the lines $D_h$
through $T$. Their labels $x_h$ are distinct by Lemma~\ref{lem:limit}
and exhaust $L$.
\end{proof}

\begin{prop}\label{prop:long}
If $e\ge P+3$ and some degree exceeds $k$, a projective plane of
order $q$ exists.
\end{prop}
\begin{proof}
Our aim is to group the rows of the remaining square into $q+1$
classes of $q-1$ disjoint rows. The original long line gives us
$q+2$ classes instead. We will show that we can discard an empty
class or combine two incomplete ones.

\smallskip\noindent\emph{The columns missed by a complete class.}
Use the orientation of Lemma~\ref{lem:block}. In $\core$, partition
the rows into $q+2$ classes $B_h$ according to the former point $x_h$
on $L$. Rows within a class are disjoint. Write $r=q-1$.
Every row avoids exactly $q^2-2-q(q-1)=r-1$ others, and dually
each column misses $r-1$ others. Hence
\[
 b_h=r-|B_h|\ge0,\qquad \sum_h b_h=r.
\]
Call a class complete if $b_h=0$. If $s$ classes are incomplete,
then $1\le s\le r$ and $f=q+2-s\ge3$ are complete.

For a complete $B_h$, the columns uncovered by its rows form a set
$Y_h$ of size $q^2-1-rq=r$. A row outside $B_h$ meets every row
of $B_h$, hence uses exactly one column of $Y_h$. Thus two columns
of $Y_h$ are never joined in $\core$, exhausting the $r-1$ misses at
each. Two such sets intersecting must coincide, which is impossible
since a row of one complete class misses its own set and meets the
other. The sets $Y_h$ are therefore disjoint.

\smallskip\noindent\emph{The omitted index of a row.}
Suppose $s\ge2$. Fix a row $x$ of an incomplete $B_i$ and, for
each complete $B_h$, let $a$ be the column where $x$ meets $Y_h$.
The $q$ rows through $a$ belong to different classes. They omit
$B_h$ and just one incomplete class $B_j$, because all other complete
classes cover $a$. There are $b_i>0$ rows outside $B_i$ avoiding $x$.
Every such row $y$ belongs to $B_j$. Indeed $y$ is outside $B_h$ and
meets $Y_h$ away from $a$. Its $q-1$ other columns are each joined
to $a$ by different rows, since two joins on one row would repeat
a pair on $y$. Thus $x$ is the only row through $a$ disjoint from
$y$. If the class of $y$ covered $a$, its representative would be
another such row. This proves the claim. Fixing one such $y$ shows
that the omitted index $j$ depends only on $x$, independently of $h$.
Write it as $j(x)$.

\smallskip\noindent\emph{At most two incomplete classes.}
Suppose $s\ge3$ and take distinct incomplete indices $i,\ell,j$.
In each $Y_h$ exactly $b_j$ columns are uncovered by $B_j$, since
its rows meet $Y_h$ separately. Both $B_i$ and $B_\ell$ cover every
one of these columns. Thus each of $B_i,B_\ell$ has exactly $b_j$
rows with omitted index $j$.

Fix one row $x\in B_i$ with $j(x)=j$. For each complete $B_h$,
the column where $x$ meets $Y_h$ lies on a unique row
$y_h\in B_\ell$ with $j(y_h)=j$. All $y_h$ belong to the same
set of $b_j$ rows. If $y_h=y_{h'}$ for distinct $h,h'$, this row
meets $x$ in two distinct columns, since $Y_h$ and $Y_{h'}$ are
disjoint. Thus $h\mapsto y_h$ is injective, giving the contradiction
\[
 f\le b_j\le r-(s-1)=q-s=f-2.
\]
If $s=2$, the incomplete classes have combined size $r$. Each of
their rows meets every row in a complete class, so its $r-1$
avoiders are precisely the other rows of this union. Merge the two
classes. For $s=1$ the incomplete class is empty and is discarded.

\smallskip\noindent\emph{Restoring the plane.}
There are now $k$ complete classes $X_i$, and their corresponding
$Y_i$ partition all columns. The diagonal blocks $X_i\times Y_i$
are empty and each other block is a perfect matching. Adjoin a point
$x'_i$ to every row in $X_i$, one new point $T'$, the $k$ lines
$Y_i\cup\{x'_i,T'\}$ and the line $L'=\{x'_1,\ldots,x'_k\}$.
Two old lines in one class now meet at its new point, and two from
different classes meet in $\core$. Each old line meets each new line
once by the block description. New lines meet at $T'$ or at a point
of $L'$. All $N$ points and $N$ lines have degree $k$, and the pair
count gives a plane of order $q$.
\end{proof}

\section{The threshold and the extremal number}\label{sec:threshold}

\begin{lemma}[The anti-flag construction]\label{lem:witness}
A projective plane of order $q$ gives a rectangle-free array of side
$n$ with $P+3$ marks, a row of degree $k+1$ and a column of degree $k+1$.
\end{lemma}
\begin{proof}
Take a line $L$ and a point $p$ off it, possible since $N>k$.
Add a row $I$ and a column
$x$, marking just $(L,x),(I,p),(I,x)$ among the new cells.
The new row meets $L$ only at $x$, and meets any other old row in
at most $p$. No pair of old rows gains a common point. There are
$P+3$ marks and both $L$ and $p$ have degree $k+1$. This is the construction of
\cite[Construction 3.1 and Proposition 3.2]{Yan}, which works in
any plane.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:boundary}]
Suppose an array with $e=P+3$ fails to complete. A long object
gives a plane by Proposition~\ref{prop:long}. Otherwise orient so
that $R\ge S$. We have $\delta=k-3$, and Theorem~\ref{thm:criterion}
forces $RS<\delta$. Thus \eqref{eq:D} fails by
Corollary~\ref{cor:drow}. Propositions~\ref{prop:shape} and
\ref{prop:merge} give a plane.

Conversely, the array of Lemma~\ref{lem:witness} cannot be completed
while retaining its long line.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
If $\Good(q,h)$ holds, so does $\Good(q,h')$ for $0\le h'\le h$,
since the latter quantifies over a subset of the arrays. We have
\[
 kn-(q-3)=P+4,\qquad kn-(q-2)=P+3 .
\]
Theorem~\ref{thm:A} therefore gives $\Good(q,q-3)$. On the other
hand, $k+1$ marks in a single row and none elsewhere form a
rectangle-free array which cannot complete. Hence $\Good(q,h)$ fails
for $h\ge kn-(k+1)$. This proves existence and the lower bound.
In particular $D(q)=h$ is equivalent to $\Good(q,h)$ together with
the failure of $\Good(q,h+1)$.

If a plane exists, Lemma~\ref{lem:witness} gives failure at $q-2$,
so $D(q)=q-3$. Conversely, if $D(q)=q-3$, a witness to failure
at $q-2$ has at least $P+3$ marks. By Theorem~\ref{thm:A} it has
exactly $P+3$, so Theorem~\ref{thm:boundary} gives a plane. In the
absence of a plane this also proves $\Good(q,q-2)$.
\end{proof}

\begin{cor}\label{cor:three}
Let $\mathcal R$ denote existence of a $k$-regular rectangle-free
array of side $n$, and $\Pi$ existence of a projective plane of order
$q$. Then
\[
\begin{array}{ccl}
\mathcal R & \Pi & \text{conclusion}\\ \hline
\text{yes}&\text{either}&z(n)=kn,\\
\text{no}&\text{yes}&z(n)=P+3,\\
\text{no}&\text{no}&z(n)\le P+2 .
\end{array}
\]
When $\mathcal R$ fails, $D(q)=kn-z(n)-1$.
\end{cor}
\begin{proof}
An array with more than $kn$ marks contradicts Theorem~\ref{thm:A}.
A regular array achieves $kn$. If no regular array exists then no
array completes, so Theorem~\ref{thm:A} gives $z(n)\le P+3$.
Equality is equivalent to $\Pi$ by Theorem~\ref{thm:boundary}.
In this situation $\Good(q,h)$ holds exactly when $kn-h>z(n)$,
which gives the formula for $D(q)$.
\end{proof}

\subsection{A determinant obstruction}
The determinant condition in Proposition~\ref{prop:det} appears in
Payne \cite[p.~277]{Payne72} and is proved again by Philbrook and
Peet \cite[Theorem 3.1]{PP}. Payne's Theorems 5.1 and 5.2
\cite[pp.~277--278]{Payne72} give further restrictions without any
assumption of cyclicity. For $q\equiv3\pmod8$, no prime
$p\equiv7\pmod8$ can occur to odd exponent in $q-1$. For
$q\equiv1\pmod8$, no prime $p\equiv3\pmod8$ can occur to odd
exponent in $q+1$.

At the foot of p.~278 Payne adds the hypothesis that the incidence
matrix is circulant. The difference-set calculation reported after
Theorem~5.6 \cite[pp.~279--280]{Payne72} excludes \emph{cyclic} regular antipodal
planes for $4\le q\le401$. Here cyclicity means that a cyclic group
of automorphisms acts regularly on points \cite[p.~5, footnote~1]{ABW}.
The unrestricted assertion in \cite[Theorem 4.7(3)]{HHM21} and
\cite[Section 6]{Yan} does not follow from this calculation.
The exclusion for $4\le q\le14$ has a separate justification
\cite[Corollary 2.9]{ABW}. The general nonexistence question for
$q\ge4$, Yan's Conjecture~9.2 \cite{YanCapped}, remains open.

\begin{prop}\label{prop:det}
For the incidence matrix $H$ of a $k$-regular rectangle-free array
of side $n$, putting $m=n/2$ gives
\[
 (\det H)^2=k^2(q-1)^{m-1}(q+1)^m .
\]
If $m$ is odd then $q+1$ must be a square. If $m$ is even then
$q-1$ must be a square.
\end{prop}
\begin{proof}
Each line avoids exactly one other line by \eqref{eq:counts}.
Disjointness pairs the lines. Let $M$ be the permutation matrix
interchanging each pair and $\mathbf J$ the all-ones matrix. Then
$HH^{\mathsf T}=qI+\mathbf J-M$. On vectors antisymmetric on
each pair the eigenvalue is $q+1$, with multiplicity $m$. On
vectors constant on pairs and orthogonal to the all-ones vector it
is $q-1$, with multiplicity $m-1$. On the constant vector it is
$k^2$. This gives the formula. Since $\det H$ is an integer,
removing the even powers and the factor $k^2$ leaves the base of
the odd power with even valuation at every prime. Equivalently,
$q+1$ must be a square for $q\equiv0,3\pmod4$, and $q-1$ for
$q\equiv1,2\pmod4$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:powers}]
Write $q=p^h$ with $p$ prime and $h\ge1$.
Suppose a regular array exists. If Proposition~\ref{prop:det}
requires $q+1=b^2$ with $b>0$, then $(b-1)(b+1)=p^h$.
Both factors exceed one, so $p$ divides their difference $2$.
The only two powers of two greater than one differing by two are
$2$ and $4$. Thus $q=8$, which Adriaensen, Bamberg and Williford
\cite[Theorem 2.8]{ABW} exclude. See Appendix~\ref{app:eight} for an alternative proof.

In the other case $q-1=x^2$ and $q\equiv1,2\pmod4$.
All powers of two in our range are divisible by four, so $p$ is odd
and $x$ is even. Since two positive squares cannot differ by one,
$h$ is odd. Suppose $h\ge3$.
In $\mathbb Z[i]$ the factors $x+i$ and $x-i$ of $p^h$ are coprime,
since the norm of any common divisor divides both $4$ and $p^h$.
Unique factorization makes each factor an $h$th power up to a unit.
Raising to the $h$th power permutes the four units, so
$x+i=(a+bi)^h$ for integers $a,b$. The imaginary part is divisible
by $b$, hence $b=\pm1$. Taking norms gives $a^2+1=p$, so $a$ is
even and nonzero. Expanding the imaginary part and dividing by the
sign of the constant term gives
\[
 1+\sum_{j=1}^{(h-1)/2}(-1)^j\binom h{2j}a^{2j}=\pm1 .
\]
The left side is $1$ modulo $4$, so the sum must vanish.
Let $\nu$ denote the $2$-adic valuation. The $j=1$ term in the sum
has valuation $\nu(h-1)-1+2\nu(a)$. For $j\ge2$ the identity
\[
 2j(2j-1)\binom h{2j}=h(h-1)\binom{h-2}{2j-2}
\]
gives a valuation of at least $\nu(h-1)-1-\nu(j)+2j\nu(a)$.
This is strictly larger, since $\nu(a)\ge1$ and $\nu(j)\le j-1$.
A sum with a unique term of least valuation cannot vanish.
Thus $h=1$ and $q=4(x/2)^2+1$ is prime. This excludes regular
arrays throughout the range of the corollary.

Since $q$ is a prime power, the plane $\mathrm{PG}(2,q)$ exists.
Lemma~\ref{lem:witness} gives the lower bound $P+3$.
Theorem~\ref{thm:A} and the exclusion of a regular array give the
matching upper bound.
\end{proof}

\begin{cor}\label{cor:seven}
We have $z(58)=459$.
\end{cor}
\begin{proof}
At $q=7$, $m=29$ and $q+1=8$ is nonsquare. Thus
Proposition~\ref{prop:det} and Theorem~\ref{thm:A} give $z(58)\le459$.
The plane over $\mathbb F_7$ gives $8\cdot57+3=459$ marks by
Lemma~\ref{lem:witness}.
\end{proof}

\begin{cor}\label{cor:twelve}
At order $12$ we have $z(158)\le2044$ and
\[
 z(158)=2044\quad\Longleftrightarrow\quad
 \text{a projective plane of order }12\text{ exists}
 \quad\Longleftrightarrow\quad D(12)=9 .
\]
\end{cor}
\begin{proof}
Here $m=79$ and $q+1=13$ is nonsquare. Thus the regular case
is excluded by Proposition~\ref{prop:det}, and $P=13\cdot157=2041$.
Apply
Corollary~\ref{cor:three} and Theorem~\ref{thm:B}.
\end{proof}

\begin{remark}\label{rem:known}
For $q=7$ and $q=9$, Proposition~\ref{prop:det} requires $8$ to
be a square in each case, ruling out regularity
\cite[Proposition 6.1]{Yan}. At $q=9$, Corollary~\ref{cor:powers}
therefore recovers $z(92)=913$. At $q=8$ the test allows $9$.
Here we use Adriaensen, Bamberg and Williford
\cite[Theorem 2.8]{ABW}, who exclude order eight by checking
signings of biplanes. See also \cite[Proposition 6.3]{Yan}.
Appendix~\ref{app:eight} gives a direct proof of this exclusion
without using the classification of biplanes.
Theorem~\ref{thm:A} now gives $z(74)\le660$, and the plane over
$\mathbb F_8$ gives equality by Lemma~\ref{lem:witness}.
All three values, including $z(58)=459$, are in
\cite[Theorem 1.2]{Yan}.
\end{remark}

\paragraph{Why zero deficit needs a separate argument.}
In the application of Yan's Corollary~1.4 and in the argument for
Theorem~9.4 and Remark~9.5 of \cite{YanCapped}, the exclusion of a
regular array requires evidence for the order in question.
For instance, consider the range $4\le q\le183$ of that theorem.
Assume a plane exists, the rectangular bound of Yan's Conjecture~9.1
holds, and Yan's $B(q)$ holds. Starting with at least $P+4$ marks,
keep exactly $P+4$. The rectangular bound forces both degree caps
by the argument of Lemma~\ref{lem:limit}, valid here as well.
Continue adding marks under the caps until no such insertion is
possible. The final deficit lies between $0$ and $q-3$.
Yan's Theorem~1.2 excludes positive deficits through
$\lfloor(q-1)/3\rfloor\le60$, and $B(q)$ excludes the larger ones.
At zero the array is regular and has $kn>P+3$ marks.
Thus to conclude $z(n)=P+3$ from this argument one must also
exclude regular arrays. With this additional hypothesis the
anti-flag construction gives equality. The issue at zero does
not affect the positive-deficit insertion argument in
Corollary~\ref{cor:capped}.

\section{All arrays at the boundary}\label{sec:classes}

At $P+3$ marks we can tell which construction to use from two
tests. Is there a degree above $k$? If all degrees are at most $k$,
is $RS\ge k-3$? We describe the three constructions first. Row and column
labels may be permuted independently, and we allow transposition.

\subsection*{Type 1. Deletion from a regular array}
Delete any $k-3$ marks from a regular rectangle-free array of side $n$.
This leaves $P+3$ marks. We keep all labels when completing the array.

\subsection*{Type 2. Splitting classes at a nonincident point and line}
Call a row or column \emph{long} if its degree exceeds $k$.
Reversing the recovery in Proposition~\ref{prop:long} produces
a long line $L$ and a long point $T$, both of degree $k+1$.

\paragraph{The square of side $q^2-1$.}
In a plane choose a line $L'$ and a point $T'$ off it. Delete $L'$
and the lines through $T'$, and delete $T'$ and the points $x'_i$
on $L'$. This leaves the elliptic semiplane of type L described in
\cite[Remark 1.8]{BHKT18}. We call the remaining square $\core$ the
\emph{core}. Group its rows by their
former intersections $x'_i$ with $L'$ to form $X_i$. Group the
points according to which line $T'x'_i$ contained them to form $Y_i$.
Each class has size $q-1$. The square is $q$-regular, since a
remaining line loses just its point of $L'$ and a remaining point
loses just its join to $T'$. A row of $X_i$ meets $T'x'_i$ at the
deleted point and each other line through $T'$ in a surviving point.
So the diagonal blocks are empty and the off-diagonal blocks are
perfect matchings.

\paragraph{Reattaching the rows and columns.}
Partition the rows and columns into $k+1$ indexed pairs of pieces
$(B_h,A_h)$. Either or both pieces in a pair may be empty.
Require each nonempty piece
to lie within one class on its side, and require
\begin{equation}\label{eq:empty}
 \core[B_h,A_h]\text{ to contain no mark for every }h .
\end{equation}
Introduce points $x_1,\ldots,x_{k+1},T$. Adjoin $x_h$ to each row
in $B_h$ and introduce the lines
\[
 D_h=A_h\cup\{x_h,T\},\qquad L=\{x_1,\ldots,x_{k+1}\}.
\]

\paragraph{Checking the construction.}
Rows gaining the same point were disjoint. A row of $B_h$ meets
$D_h$ only in $x_h$ by \eqref{eq:empty}, and any other $D_j$ at
most once since its old points in $A_j$ lie in one column class.
Two $D_h$ meet only at $T$, and every other line meets $L$ once.
The number of marks is
\[
 q(q^2-1)+2(q^2-1)+3(q+2)=P+3 .
\]
Only $L,T$ are long, since $|B_h|,|A_h|\le q-1$.

\paragraph{Which partitions are possible?}
Starting with the $k$ pairs $(X_i,Y_i)$, the following two
operations give exactly the allowed choices, up to indexing.
\begin{itemize}
\item At a single index $i$, divide $X_i$ and $Y_i$ independently
into two pieces each, allowing either piece of each division to be
empty. Pair the pieces on opposite sides in either order.
\item For distinct $i,j$, replace $(X_i,Y_i),(X_j,Y_j)$ by
\[
 (X_i\setminus U,Y_i),\qquad (X_j,Y_j\setminus V),\qquad (U,V)
\]
with nonempty $U\subset X_i$, $V\subset Y_j$ and no matching edge
between $U$ and $V$.
\end{itemize}
Indeed, on either side there is one empty piece or exactly one class
is split into two nonempty pieces. A whole class cannot be paired
with a nonempty piece of another index because the intervening block
is a perfect matching. With empties on both sides, they pair together
or with the two whole classes of a single index. With one empty piece,
it must pair with part of the split class opposite it, since every
other whole class on that side requires its own index. If both sides
split, equal indices give the first operation. For different indices
the whole $Y_i$ and $X_j$ force their respective partners, leaving
the second operation and its matching restriction.

\subsection*{Type 3. Splitting a point and replacing two lines by three}
Read the merging operation in Proposition~\ref{prop:merge} backwards,
as in Figure~\ref{fig:split}.
In a plane take two lines $L_*,T_*$ meeting at $r$, choose
$d\in T_*\setminus\{r\}$, and write
\[
 L_*\setminus\{r\}=A_0\sqcup C_0,\qquad
 |C_0|=a,\quad |A_0|=q-a,\quad 1\le a\le q-1 .
\]
Write $Z_0=T_*\setminus\{r,d\}$. Split $d$ into $p,p'$ and replace
$L_*,T_*$ by the three lines of \eqref{eq:split},
\[
 i=\{r,p\}\cup A_0,\qquad M=\{r,p'\}\cup C_0,\qquad
 T=\{p,p'\}\cup Z_0 .
\]
A surviving line through $d$ meets $L_*$ away from $r$. Replace
$d$ on that line by $p$ if the intersection is in $C_0$, and by
$p'$ if it is in $A_0$. The new point and the intersection with $L_*$ then lie on
different lines among $i,M$. All other surviving rows stay unchanged.

Two surviving rows acquire no new common point. On a surviving line
through $d$, the point of $L_*$ and the replacement for $d$ belong
to opposite lines among $i,M$, and only the replacement lies on $T$.
A surviving line off $d$ meets $i,M$ only within its old intersection
with $L_*$ and meets $T$ only within its old intersection with $T_*$.
The three special lines meet pairwise at $r,p,p'$. Thus the array
is rectangle-free. The only possibly positive deficits are
\[
 u_i=v_{p'}=a-1,\qquad u_M=v_p=q-a-1 .
\]
Their sum on either side is $q-2=k-3$, giving $P+3$ marks.
For $q\ge7$, $RS\le4<k-3$ precludes completion.

\paragraph{The order-five example.}\label{ex:five}
The construction and degree count above also work for $q=5$.
Take $a=2$ in $\mathrm{PG}(2,5)$. Lines $i,M$ have sizes $5,4$ and
points $p,p'$ have degrees $4,5$, respectively. All other degrees
are six. We show directly that every blank is blocked.

Indeed, $i$ and $M$ already share $r$, which blocks $(i,p')$ and
$(M,p)$. For any other blank $(j,x)$, transpose if necessary so that
$x$ has degree six. Write $t=6-|j|$. Of the total deficit three, $t$
lies on $j$. Thus the six rows through $x$ cover at least $30-(3-t)$
distinct other columns. They miss at most $4-t$ of the $31$ others,
whereas $j$ contains $6-t$. At least two columns of $j$ therefore
give rectangles upon insertion.

\paragraph{The endpoint of the split.}
The endpoint $a=1$ is Yan's triangle construction
\cite[Remark 9.6, p.~15]{YanCapped}. Indeed, for three noncollinear
points $p_1,p_2,p_3$ take $L_*=p_1p_2$, $r=p_2$, $d=p_3$,
$T_*=p_2p_3$ and $C_0=\{p_1\}$. Keep the former labels of $L_*,d$
for $i,p'$ and that of $T_*$ for $T$. The three old lines
$p_1p_2,p_2p_3,p_3p_1$ lose $p_1,p_2,p_3$, respectively.
The new point $p$ lies on all three lines, and the new line $M$
contains all three old points. The cell $(M,p)$ stays blank.
Both new objects have degree three, giving deficit $q-2$ on
each side.

\subsection*{Recognizing the three types}
\begin{theorem}\label{thm:classes}
Every rectangle-free array of side $n$ with $P+3$ marks belongs
to exactly one of the three types above.
\begin{enumerate}
\item Type~1 consists of the completable arrays.
\item Type~2 consists of the arrays with a degree exceeding $k$.
\item Type~3 consists of the arrays with every degree at most $k$
and no completion, equivalently those with these degree bounds
and $RS<k-3$.
\end{enumerate}
Every allowed choice in the three constructions gives a rectangle-free
array of the stated size. Uniqueness here refers only to the type.
The plane and splitting data are not asserted to be unique.
\end{theorem}
\begin{proof}
We have checked the constructions. For the converse we recover
the data from the array.

A completable array is precisely of type 1, since $kn-(P+3)=k-3$.
Its regular parent is unique by Theorem~\ref{thm:criterion}.

\smallskip\noindent\emph{An excessive degree.}
Given a long object, Lemma~\ref{lem:block} and the
construction in Proposition~\ref{prop:long} yield exactly such a
plane and core. Each original $B_h$ lies within one $X_i$, since its
rows are pairwise disjoint in the core and rows from different classes
meet. The old columns $A_h$ on $D_h$ partition the surviving columns
since each lost exactly one mark. They are pairwise noncollinear in
the core and so lie in one $Y_j$ per piece. A mark in the indicated
block would give a second intersection with $D_h$. Thus the original
array is recovered cell by cell.

\smallskip\noindent\emph{Bounded degrees and no completion.}
Transpose if necessary to have $R\ge S$.
By Theorem~\ref{thm:criterion}, $RS<k-3=\delta$.
Corollary~\ref{cor:drow} now gives a row violating \eqref{eq:D}.
Propositions~\ref{prop:shape} and \ref{prop:merge} give the two
plane lines \eqref{eq:merged} and the two families of joins.
Choosing $a=t+1$ in this construction restores each join to its
original endpoint and restores the three special rows. This covers
$h=0$ as well, initially with $a=q-1$. Interchanging $A_0,C_0$,
$i,M$ and $p,p'$ simultaneously gives the same incidences with
parameter $q-a$. Thus $1\le a\le\lfloor q/2\rfloor$ suffices,
and the endpoint $h=0$ can be represented by $a=1$ after recovery.
The switch is made only after the plane has been recovered, since
the argument starting from a violating row requires $t>0$.

The three tests are mutually exclusive and exhaustive by
Theorem~\ref{thm:criterion}.
\end{proof}

\subsection*{The two degree spreads}
The \emph{spread} of a vertex class is its maximum degree minus its
minimum degree. Write $\operatorname{spr}_R(A)$ for the row spread
and $\operatorname{spr}_C(A)$ for the column spread. Relabelling
preserves the ordered pair and transposition interchanges the entries.

\begin{cor}[Degree spreads]\label{cor:degree-spreads}
Suppose that a projective plane of order $q$ exists and that there
is no $k$-regular rectangle-free array of side $n$. Put
\[
 L_q=\left\lceil\frac{q-2}{2}\right\rceil,\qquad
 H_q=1+\left\lfloor\frac q2\right\rfloor.
\]
As $A$ runs over the arrays attaining $z(n)$, the ordered pairs
$(\operatorname{spr}_R(A),\operatorname{spr}_C(A))$ form exactly
\[
 \{(d,d):d\in\mathbb Z,\ L_q\le d\le q-2\}
 \ \cup\ \{H_q,H_q+1,\ldots,q\}^{\,2}.
\]
Either spread is minimal precisely for a type~3 modification with
$|2a-q|\le1$. Both spreads then equal $L_q$.
\end{cor}
\begin{proof}
Corollary~\ref{cor:three} gives $z(n)=P+3$.
Type~1 would require a regular array. By Theorem~\ref{thm:classes}
every extremizer therefore has type~2 or~3, and every allowed
construction of either type gives an extremizer.

\smallskip\noindent\emph{Type 2.}
The line $L$ and the point $T$ have degree $q+2$.
Every row and column of the core gains one mark, giving degree $k$.
The new row $D_h$ has degree $2+|A_h|$ determined by a column piece,
and the new column $x_h$ has degree $2+|B_h|$ determined by a row
piece. On each side $q+2$ pieces cover $q+1$ classes of size $q-1$
without mixing classes. Either one piece is empty or exactly one
class splits into two nonempty pieces. This count applies even when
the two indices differ. On each side the degree multiset thus has
$n-3$ copies of $k$ together with
\[
 q+2,\qquad 2+b,\qquad k-b \qquad(0\le b\le q-1).
\]
Either endpoint gives another copy of $k$. The spread is
$q-\min(b,q-1-b)\in[H_q,q]$.

For any prescribed $u,v\in\{H_q,\ldots,q\}$ choose a single
index $i$. Cut $q-u$ columns from $Y_i$ and $q-v$ rows from $X_i$,
pair the chosen pieces and pair their complements. Both sizes lie
between $0$ and $\lfloor(q-1)/2\rfloor$. Since the entire diagonal
block $X_i\times Y_i$ is empty, the choices are independent,
including either or both empty cuts. This gives the ordered pair $(u,v)$.

\smallskip\noindent\emph{Type 3.}
On each side $n-2$ degrees equal $k$ and the two remaining degrees
are $a+2$ and $q-a+2$. One of these equals $k$ at $a=1$ or $q-1$.
Both spreads are $q-1-\min(a,q-a)$. The expression is invariant
under the simultaneous exchange in Theorem~\ref{thm:classes}.
With $1\le a\le\lfloor q/2\rfloor$ it ranges from $q-2$ down to
$L_q$. For each integer $d$ in this interval choose $a=q-1-d$.
The minimum occurs exactly when $\min(a,q-a)=\lfloor q/2\rfloor$.
Since $H_q>L_q$, this proves the asserted equality condition.
\end{proof}

The two parts of the union overlap on the diagonal from $H_q$ to
$q-2$. Thus the number of pairs is $(q-H_q+1)^2+H_q-L_q$.
Equal spreads alone do not determine the type. For example, at
$q=8$ both types realize $(5,5)$, only type~3 realizes $(4,4)$,
and neither realizes $(4,5)$.
The proof of Corollary~\ref{cor:powers} supplies both hypotheses for
every prime power $q\ge7$ except possibly when $q$ itself is a prime
of the form $4s^2+1$. This includes every square prime power $q\ge9$.
For the exclusion at $q=8$, see Remark~\ref{rem:known} and the
direct proof in Appendix~\ref{app:eight}.
Figure~\ref{fig:spreads} displays the pairs at orders $7$, $8$ and $9$.

\begin{figure}[htbp]
\centering
\setlength{\arraycolsep}{3.0pt}
\renewcommand{\arraystretch}{1.04}
\newcommand{\IIonly}{\bullet}
\newcommand{\IIIonly}{\circ}
\newcommand{\both}{\odot}
\newcommand{\missingpair}{\cdot}
\begin{minipage}[t]{.30\linewidth}
\centering
$q=7$\quad 17 pairs\par\smallskip
$\begin{array}{r|ccccc}
 &3&4&5&6&7\\ \hline
3&\IIIonly&\missingpair&\missingpair&\missingpair&\missingpair\\
4&\missingpair&\both&\IIonly&\IIonly&\IIonly\\
5&\missingpair&\IIonly&\both&\IIonly&\IIonly\\
6&\missingpair&\IIonly&\IIonly&\IIonly&\IIonly\\
7&\missingpair&\IIonly&\IIonly&\IIonly&\IIonly
\end{array}$
\end{minipage}\hfill
\begin{minipage}[t]{.33\linewidth}
\centering
$q=8$\quad 18 pairs\par\smallskip
$\begin{array}{r|cccccc}
 &3&4&5&6&7&8\\ \hline
3&\IIIonly&\missingpair&\missingpair&\missingpair&\missingpair&\missingpair\\
4&\missingpair&\IIIonly&\missingpair&\missingpair&\missingpair&\missingpair\\
5&\missingpair&\missingpair&\both&\IIonly&\IIonly&\IIonly\\
6&\missingpair&\missingpair&\IIonly&\both&\IIonly&\IIonly\\
7&\missingpair&\missingpair&\IIonly&\IIonly&\IIonly&\IIonly\\
8&\missingpair&\missingpair&\IIonly&\IIonly&\IIonly&\IIonly
\end{array}$
\end{minipage}\hfill
\begin{minipage}[t]{.33\linewidth}
\centering
$q=9$\quad 26 pairs\par\smallskip
$\begin{array}{r|cccccc}
 &4&5&6&7&8&9\\ \hline
4&\IIIonly&\missingpair&\missingpair&\missingpair&\missingpair&\missingpair\\
5&\missingpair&\both&\IIonly&\IIonly&\IIonly&\IIonly\\
6&\missingpair&\IIonly&\both&\IIonly&\IIonly&\IIonly\\
7&\missingpair&\IIonly&\IIonly&\both&\IIonly&\IIonly\\
8&\missingpair&\IIonly&\IIonly&\IIonly&\IIonly&\IIonly\\
9&\missingpair&\IIonly&\IIonly&\IIonly&\IIonly&\IIonly
\end{array}$
\end{minipage}
\par\medskip
$\IIonly$ type 2 only\qquad $\IIIonly$ type 3 only\qquad
$\both$ both types\qquad $\missingpair$ unattainable
\caption{Row spread down the left, column spread across the top.
Each pair is counted once, even when both types attain it.}
\label{fig:spreads}
\end{figure}

\paragraph{Nearly regular extremal graphs.}
Dam\'asdi, H\'eger and Sz\H{o}nyi \cite[Questions 3.34 and 3.35]{DHS13}
asked for extremal graphs with both classes nearly regular for equal
part sizes, or with at least one such class for general sizes.
A nearly regular class has spread at most one. Here neither class
can be nearly regular since $L_q\ge3$. A smaller square example
already follows from Tan's list up to isomorphism and transposition
\cite[Section 5, pp.~8 and~15]{Tan22v2}. At side $24$, each class
of every extremal $C_4$-free example has spread two.

Bogn\'ar \cite{Bognar24} reported several counterexamples in 2024.
Bogn\'ar and Egyh\'azi \cite{BEtdk25} announced infinitely many
counterexamples based on projective planes in 2025. H\'eger
\cite{Heger26}, reporting joint work with both authors in 2026,
announced that for infinitely many square sizes no extremizer has
even one nearly regular class. These abstracts do not specify the
sizes or the pairs of spreads. The full 2025 TDK report was
unavailable for comparison, so the extent of overlap with
Corollary~\ref{cor:degree-spreads} remains undetermined.
For a related vertex split in ordinary graphs see He, Ma and Yang
\cite[p.~38]{HMY19v1}. The anti-flag construction of
Lemma~\ref{lem:witness} gives $(q,q)$ whenever it is extremal.

\clearpage
\appendix
\section{A direct check at order eight}\label{app:eight}
Why does the determinant test leave $q=8$? It asks that $q+1=9$
be a square. We show here that the signs forced by a regular array
are already inconsistent. This gives a second proof of the exclusion
in \cite[Theorem~2.8]{ABW}. We keep track of the directions
of cycles in a biplane. This lets us test the signs directly,
without using the classification of the four biplanes in \cite{SM78}.

\paragraph{From 74 rows to 37.}
Suppose that $H$ is a rectangle-free $9$-regular array of side $74$.
As in Proposition~\ref{prop:det}, disjointness pairs the rows.
It also pairs the columns. With the corresponding permutation
matrices $M_r,M_c$ we have
\[
 HH^{\mathsf T}=8I+\mathbf J-M_r,\qquad
 H^{\mathsf T}H=8I+\mathbf J-M_c.
\]
Associativity and the row and column sums give $M_rH=HM_c$.
List one member of each pair first and then their partners in the
same order. In these coordinates
\[
 H=\begin{pmatrix}X&Y\\ Y&X\end{pmatrix},\qquad B=X+Y,\qquad W=X-Y.
\]
The supports of $X$ and $Y$ are disjoint since paired columns are
disjoint. Thus $B$ is binary and $W_{ij}^2=B_{ij}$. Adding and
subtracting the blocks of the two Gram matrices gives
\[
 BB^{\mathsf T}=B^{\mathsf T}B=7I+2\mathbf J,\qquad
 WW^{\mathsf T}=W^{\mathsf T}W=9I.
\]
Any two rows of $W$ overlap in two positions. Their signs agree at
one and disagree at the other. The same holds for any two columns.

\paragraph{Reading a column as a permutation.}
Fix a row and call its nine occupied columns vertices. Change column
signs so that this row has nine plus signs. Each other row meets the
fixed row in a pair of vertices. Each pair occurs once, since those
two columns have just one further row in common. We may therefore
label the other $36$ rows by the edges of $K_9$. In the row for an
edge its endpoints have opposite signs.

Consider any of the $28$ columns outside the fixed row's support.
Direct each of its nine edges from the endpoint whose sign in that
row agrees with the column entry to the other endpoint. Each vertex
column meets the outside column twice, with one agreement and one
disagreement. Thus at every vertex one edge enters and one leaves.
The successor map $p$ is a permutation without cycles of length one
or two. Two outside columns share two edges. They travel along one in
the same direction and along the other in opposite directions. For
their permutations $p,r$ this says
\[
 \#\{i:p(i)=r(i)\}=1,\qquad
 \#\{i:p(r(i))=i\}=1.
\]
Reversing a whole column replaces its permutation by its inverse
and preserves the two requirements.

\clearpage
\paragraph{The forced choices.}
Relabel the vertices as $0,\ldots,8$ so that a chosen first
permutation has consecutive cycles in one of the four forms below.
For instance, the second form is $(0\,1\,2\,3\,4\,5)(6\,7\,8)$.
Reverse each remaining column if necessary so that the successor
of $0$ is smaller than its predecessor. This already holds for the
first permutation.

For $1\le x<y\le8$, the rows for $\{0,x\}$ and $\{0,y\}$ meet in
the vertex column $0$. They must meet in precisely one more column.
It follows that exactly one of the $28$ permutations must satisfy
\[
                   p(0)=x,\qquad p(y)=0.
\]
Call $(x,y)$ its label. Equivalently, the two overlap conditions
prevent two permutations from having the same label, and there
are $\binom82=28$ labels.

\paragraph{How a branch closes.}
Pick an unused label. Its two prescribed arrows leave seven sources
and seven targets, so $7!=5040$ bijections suffice. Discard those
with a fixed point or a transposition and those failing either overlap
test against a permutation already chosen. An empty list rules out
the current branch. Otherwise try every remaining bijection. Choosing
a label with a short list makes this test particularly effective.

\begin{center}
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
 & \multicolumn{4}{c}{Number of permutations already chosen}\\
First cycle lengths & 1 & 2 & 3 & 4\\
\midrule
$9$       & 1 & 193 & 3,879 & 3,346\\
$6+3$     & 1 & 189 & 3,900 & 3,376\\
$5+4$     & 1 & 180 & 3,640 & 3,040\\
$3+3+3$   & 1 & 192 & 3,924 & 3,315\\
\bottomrule
\end{tabular}
\end{center}
The table counts nodes of the supplied search trees, including
nodes at which a required list is empty. The trees have no branch
beyond the last column. This depth bound concerns the chosen order
of the tests. It does not assert that every four compatible
permutations lead immediately to a contradiction.

\paragraph{Checking that no choice was lost.}
In \texttt{Q9/} (where $9$ denotes the row degree $k=q+1$),
each node specifies a label and its children.
Lean first checks that the label is valid and unused. For this label
a bit records one of the $5040$ bijections in lexicographic order.
The mask for an arrow $i\to j$ records all bijections containing
that arrow. Bitwise operations on these masks implement the
cycle and overlap tests. The file \texttt{PermBits.lean} verifies
the mask table from a recurrence for permutations of seven letters.

The checker requires every surviving bit to be covered by a child
with the prescribed nine arrows and a checked subtree. At a leaf
this forces the surviving mask to be zero. Induction therefore
rules out a family at the root of each tree. The files in
\texttt{Q9/Cases/} supply the trees, and \texttt{Certificate.lean}
proves this implication. Thus the regular array cannot exist.

\clearpage
\section*{Contributions and verification}\label{sec:verification}
The author set the questions, pursued a structural proof for all
$q\ge7$ and coordinated the mathematical, computational and formal checks.
ChatGPT and Codex contributed mathematical ideas, developed and reviewed
proofs, wrote and ran code, produced the Lean formalizations, and drafted
and revised most of the manuscript. Claude reviewed proofs, reported separate computational
checks and suggested clarifications, the examples at orders three and five
and inclusion of the broader prime-power result from the public report.
Gemini suggested revisions to the notation and exposition.

The author does not claim to have personally checked or rederived every proof.
The checks were internal and may share errors. There has been no external peer review.

\paragraph{Public report and Lean sources.}
This paper draws on the author's
\href{https://github.com/yeongjun-math/zarankiewicz-grid/blob/5968c82e3f42aa51f4b2973261b4829a3718b91d/results/grid-research-report-v2.pdf}{\underline{public report}},
\emph{Completion, Stability, and Supersaturation in the
Zarankiewicz Problem and Finite Projective Planes} (version 2.0.0,
review copy). The table gives the corresponding numbers in the report
and links to the \href{https://github.com/yeongjun-math/zarankiewicz-grid/tree/5968c82e3f42aa51f4b2973261b4829a3718b91d/lean}{\underline{Grid library}}
at commit \href{https://github.com/yeongjun-math/zarankiewicz-grid/tree/5968c82e3f42aa51f4b2973261b4829a3718b91d}{\texttt{5968c82}}
of \nolinkurl{yeongjun-math/zarankiewicz-grid}.

The submission includes the extensions \texttt{GridExtra} and \texttt{Q9}
(starred entries). In \texttt{anc/lean/}, run \texttt{lake build} with
Lean~4.37.0. Lake fetches \texttt{Grid} at the pinned commit and builds both
extensions. Then run \texttt{lake env lean Audit.lean} to display the main
statements and their axiom dependencies.

\begin{center}
\phantomsection\label{tab:lean}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lll@{}}
\hline
This paper & Public report & Lean declaration\\
\hline
Theorem~\ref{thm:criterion} & Theorem 5.1 & \href{https://github.com/yeongjun-math/zarankiewicz-grid/blob/5968c82e3f42aa51f4b2973261b4829a3718b91d/lean/Grid/Main/Criterion.lean#L56}{\texttt{Criterion}}\\
Theorem~\ref{thm:boundary} & Proof of Theorem 5.9 & \href{https://github.com/yeongjun-math/zarankiewicz-grid/blob/5968c82e3f42aa51f4b2973261b4829a3718b91d/lean/Grid/Main/Results.lean#L34}{\texttt{Boundary}}, \href{https://github.com/yeongjun-math/zarankiewicz-grid/blob/5968c82e3f42aa51f4b2973261b4829a3718b91d/lean/Grid/Plane/Witness.lean#L44}{\texttt{PlaneWitness}}\\
Theorem~\ref{thm:A} & Theorem 5.4 & \href{https://github.com/yeongjun-math/zarankiewicz-grid/blob/5968c82e3f42aa51f4b2973261b4829a3718b91d/lean/Grid/Main/CorollaryA.lean#L28}{\texttt{CAunique}}\\
Corollary~\ref{cor:powers} & Theorem 7.4 and p.~37 & \texttt{Q9.corollary\_1\_5}$^*$\\
Corollary~\ref{cor:capped} & Argument after Theorem 5.1 & \href{https://github.com/yeongjun-math/zarankiewicz-grid/blob/5968c82e3f42aa51f4b2973261b4829a3718b91d/lean/Grid/Main/Yan.lean#L20}{\texttt{exists\_capped\_insert}}, \href{https://github.com/yeongjun-math/zarankiewicz-grid/blob/5968c82e3f42aa51f4b2973261b4829a3718b91d/lean/Grid/Main/Yan.lean#L34}{\texttt{Yan93}}\\
Proposition~\ref{prop:det} & Lemma 7.2 & \texttt{proposition\_9\_3}$^*$\\
Theorem~\ref{thm:classes} & Theorem 5.8 & \href{https://github.com/yeongjun-math/zarankiewicz-grid/blob/5968c82e3f42aa51f4b2973261b4829a3718b91d/lean/Grid/Classes/Results.lean#L29}{\texttt{Class3}}, \href{https://github.com/yeongjun-math/zarankiewicz-grid/blob/5968c82e3f42aa51f4b2973261b4829a3718b91d/lean/Grid/Classes/Results.lean#L18}{\texttt{Class3\_cases}}\\
Theorem~\ref{thm:B} & Theorem 5.9 & \href{https://github.com/yeongjun-math/zarankiewicz-grid/blob/5968c82e3f42aa51f4b2973261b4829a3718b91d/lean/Grid/Main/Results.lean#L55}{\texttt{CB}}, \href{https://github.com/yeongjun-math/zarankiewicz-grid/blob/5968c82e3f42aa51f4b2973261b4829a3718b91d/lean/Grid/Main/Results.lean#L22}{\texttt{exact\_iff\_greatest}}\\
Corollary~\ref{cor:degree-spreads} & Corollary 7.9 & \texttt{Spread.corollary\_10\_2}$^*$\\
\hline
\end{tabular}
\end{center}

\begingroup\small
Lean covers the unique completion formula and mutual exclusion.
The equivalence \href{https://github.com/yeongjun-math/zarankiewicz-grid/blob/5968c82e3f42aa51f4b2973261b4829a3718b91d/lean/Grid/Classes/Results.lean#L42}{\texttt{Class3\_iff}}
covers both directions of the classification.
The extension proves existence of the maximum in Theorem~\ref{thm:B}
(\texttt{Threshold.theorem\_B}), the three alternatives in
Corollary~\ref{cor:three}, and Corollaries~\ref{cor:seven} and~\ref{cor:twelve}.
Capped insertion for $q\ge7$ is independent of Davies.
The classification uses Lemmas~\ref{lem:dvone} and~\ref{lem:dvtwo}.
Their Lean proofs, \href{https://github.com/yeongjun-math/zarankiewicz-grid/blob/5968c82e3f42aa51f4b2973261b4829a3718b91d/lean/Grid/Davies/Bridge.lean#L39}{\texttt{Grid.Davies.dv1}} and
\href{https://github.com/yeongjun-math/zarankiewicz-grid/blob/5968c82e3f42aa51f4b2973261b4829a3718b91d/lean/Grid/Davies/Bridge.lean#L50}{\texttt{Grid.Davies.dv2minus}}, specialize results from
\href{https://github.com/yeongjun-math/zarankiewicz-grid/blob/5968c82e3f42aa51f4b2973261b4829a3718b91d/lean/lakefile.toml#L13-L16}{\texttt{PlaneCompletion}} (commit \texttt{80f5875}).
The Lean proof of Davies's Theorem~1 uses his Theorem~3.

\paragraph{What the formal proofs check.}
For Proposition~\ref{prop:det}, Lean pairs the disjoint rows of the
given array and evaluates the determinant by a rank-one update.
For Corollary~\ref{cor:powers}, it constructs a plane over a finite field
and checks the Gaussian integer argument, including the binomial
expansion and the unique term of least $2$-adic valuation.
For Corollary~\ref{cor:degree-spreads}, it proves both the restrictions
on the spreads and the existence of an extremizer for each allowed pair.
It also checks the examples at orders three and five.

\paragraph{The direct proof at order eight.}
The proof of \texttt{Q9.no\_regular} uses kernel reduction to check
the certificates in Appendix~\ref{app:eight}. It needs neither a
classification of biplanes~\cite{SM78} nor a list of representatives.
With this proof, \texttt{Q9.headline} combines the extremal formula,
the two splittings and the degree spreads.
The small-order computations in Remark~\ref{rem:yan-small} remain
external.\par
\endgroup

\clearpage
\begingroup
\raggedright
\bibliographystyle{plain}
\bibliography{references}
\endgroup
\end{document}